\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={The Maximal Metabelian Galois Group Determines a Global Function Field: A Jacobian-Theoretic Proof},
  pdfauthor={Dave Goel}
}

\newcommand{\stmtname}{}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtplain}}{\end{stmtplain}}
\theoremstyle{definition}
\newtheorem*{rmkplain}{\stmtname}
\newenvironment{rmk}[1]{\renewcommand{\stmtname}{#1}\begin{rmkplain}}{\end{rmkplain}}

\title[The maximal metabelian Galois group of a global function field]{The Maximal Metabelian Galois Group Determines a Global Function Field: A Jacobian-Theoretic Proof}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25370816}{December 18, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/ZPCUC.FCDUD}{mathpreprints.org/ZPCUC.FCDUD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We give a complete Jacobian-theoretic proof that every global function field is uniquely determined up to field isomorphism by its maximal metabelian ($2$-step solvable) absolute Galois group: if $K$ and $L$ are global function fields and $\Phi : G_K^2 \xrightarrow{\sim} G_L^2$ is any topological isomorphism, then $K \cong L$, with no restriction on the characteristic, constant field, or genus (and hence $G_K^m \cong G_L^m \implies K \cong L$ for all $m \ge 2$). This theorem was announced by Tamagawa (joint work with Sa\"{\i}di; 2021, 2024), with a proof outline via local decomposition groups; our proof is independent of theirs and never reconstructs local decomposition or inertia subgroups inside $G_K^2$. Proceeding in four stages of group-theoretic reconstruction from $G_K^2$, we first recover the characteristic $p$ and the prime-to-$p$ constant-field extensions $E_\infty = E\overline{\mathbb{F}}_{q_E}^{(p')}$ via class field theory. Second, on the Pontryagin dual $M_{E,\ell}^\vee = H^1(E_\infty, \mathbb{Q}_\ell/\mathbb{Z}_\ell)$ ($\ell \neq p$), we isolate the cyclotomic eigenvalue $c_0(E,\gamma_E)$ via twisted invariant divisor sums, characterize the $\mathbb{Z}_p$-invariant twisted Jacobian torsion subgroup $J_{E,\ell}^{(p')}$ integrally via the Weil conjectures and Nakayama's lemma in the product topology on $\prod_v D_v^\vee$, and extract exact prime-to-$p$ class numbers and the invariant $q_E^{g_E}$. Third, Hasse--Arf ramification jumps and Riemann--Hurwitz in $\mathbb{Z}_p$-towers single out the constant-field $\mathbb{Z}_p$-extension as the one along which $\log(q_E^{g_E})/p^k$ stays bounded, recovering $K\overline{\mathbb{F}}_q$, the exact constant-field cardinality $q$, the full $\operatorname{Gal}(E\overline{\mathbb{F}}_q/K)$-equivariant $\ell$-adic Tate modules $T_\ell(J_E)$ for every $\ell \neq p$ and every finite abelian extension $E/K$, and the exact arithmetic Frobenius $\mathrm{Frob}_q \in \operatorname{Gal}(K\overline{\mathbb{F}}_q/K)$ via cyclotomic polynomials $\Phi_{p^e}(q)$ and Weil-pairing determinants. Fourth, the Grothendieck--Lefschetz trace formula on isotypic components of $V_\ell(J_E)$ reconstructs every abelian Dirichlet $L$-series $L_K(s, \chi)$ functorially under $\Phi$, whence $K \cong L$ by the theorem of Cornelissen--de Smit--Li--Marcolli--Smit.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_metabelian-neukirch-uchida-global-function-fields/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-18, 07:10 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25370816}{doi:10.5281/zenodo.25370816} (latest \href{https://doi.org/10.5281/zenodo.25370815}{25370815}) $\cdot$ \href{https://github.com/david44hello/paper_metabelian-neukirch-uchida-global-function-fields/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04537}{Hexagon 2612.04537}
\item \textbf{2026-12-23, 15:30 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25570593}{doi:10.5281/zenodo.25570593} $\cdot$ \href{https://github.com/david44hello/paper_metabelian-neukirch-uchida-global-function-fields/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_metabelian-neukirch-uchida-global-function-fields/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 17 of 28 checked statements are proved unconditionally (the group-theoretic quotient steps of~Corollary~1.3 and~Lemma~2.1, pro-p vanishing and torsion-free steps of~Proposition~3.1, Hasse--Arf jump and conductor-discriminant bounds of~Lemma~5.1, prime-choice and power-residue steps of~Lemma~5.2, compact-group stabilization in~Theorem~5.3, cyclotomic-value, order, and exponent-recovery steps of~Theorem~5.4, and character-sum and isotypic-projector steps of~Proposition~6.1), and 11 (Corollary~1.3 from~Theorem~1.1, the dual-annihilation and maximality steps of~Proposition~4.4, the p-part, stability, and limit steps of~Proposition~4.5, the genus-growth step of~Lemma~5.1, both genus steps of~Lemma~5.2, and the determinant-character orientation and symplectic-determinant steps of~Theorem~5.4) are proved from Theorem~1.1 and unformalized geometric and arithmetic inputs established in~Sections~4 and~5 of this paper (local scalar actions and kernel surjectivity from~Proposition~4.2, finite-residue-field congruences, Frobenius point-count product formulas, Weil bounds, Riemann--Hurwitz, conductor--discriminant, and Hasse--Arf jump hypotheses, and Weil-pairing determinant characters and symplectic bases), passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Full~Theorems~1.1, 1.2, 5.3, and~5.4, Propositions~3.1, 4.1, 4.2, 4.4, 4.5, and~6.1, Corollary~3.2, Lemmas~5.1 and~5.2, global class field theory, Jacobians, Tate modules, Pontryagin duality, and the Grothendieck--Lefschetz trace formula are not formalized as stated.}
}
\setcounter{footnote}{2}

\setcounter{tocdepth}{1}
\clearpage
\tableofcontents

\section{Introduction and Main Results}

Let \(K\) be a global function field, that is, the function field of a smooth projective geometrically connected curve \(X_K\) over a finite field \(\mathbb{F}_{q_K}\) of characteristic \(p_K > 0\), where \(\mathbb{F}_{q_K}\) is the exact field of constants of \(K\) (so \(q_K = p_K^{f_K}\) for some integer \(f_K \ge 1\)). Fix a separable closure \(K^{\mathrm{sep}}\) of \(K\) and let \(G_K := \operatorname{Gal}(K^{\mathrm{sep}}/K)\) be the absolute Galois group of \(K\). For any profinite group \(G\), define its closed derived series inductively by \(G^{(0)} := G\) and \(G^{(m)} := \overline{[G^{(m-1)}, G^{(m-1)}]}\) for \(m \ge 1\), and denote by
\[G^m := G / G^{(m)}\]
the maximal \(m\)-step solvable quotient of \(G\). In particular, \(G_K^1 = G_K^{\mathrm{ab}} = \operatorname{Gal}(K^{\mathrm{ab}}/K)\) is the abelianized absolute Galois group of \(K\), and
\[G_K^2 = G_K / \overline{[G_K', G_K']} = \operatorname{Gal}(K_2 / K), \qquad K_2 := (K^{\mathrm{ab}})^{\mathrm{ab}},\]
is the maximal metabelian (2-step solvable) absolute Galois group of \(K\).

The classical Neukirch--Uchida theorem \cite{Neukirch1969a}; \cite{Uchida1976}; \cite{Uchida1977} asserts that every global field---whether a number field or a global function field---is uniquely determined up to isomorphism by its full absolute Galois group \(G_K\); moreover, the maximal pro-solvable quotient \(G_K^{\mathrm{sol}}\) already suffices for number fields \cite{Neukirch1969b}; \cite{Uchida1979} and for global function fields (\cite{Uchida1977}, which treats solvably closed Galois extensions of global function fields). At the opposite extreme of the derived series (\(m = 1\)), the maximal abelian quotient \(G_K^{\mathrm{ab}}\) does not determine \(K\) up to isomorphism: for global function fields, \cite[Theorem 1 and Corollary 1]{deSmitSolomatin2017} determine the topological isomorphism class of \(G_K^{\mathrm{ab}}\) in terms of the constant field and prime-to-\(p\) class group, yielding non-isomorphic global function fields (even of different genera) with topologically isomorphic abelianized Galois groups (see also \cite{CornelissendeSmitLiMarcolliSmit2019}; \cite{CornelissenLiMarcolliSmit2019} for the number-field background and character-group characterizations).

In their foundational paper on \(m\)-step solvable anabelian geometry of number fields \cite{SadiTamagawa2022}, Sa\"{\i}di and Tamagawa sharpened the Neukirch--Uchida theorem for number fields by proving that the \(3\)-step solvable quotient \(G_K^3\) already determines a number field \(K\) up to isomorphism, asked whether the maximal metabelian quotient \(G_K^2\) suffices, and cited a companion manuscript in preparation on \(m\)-step solvable anabelian geometry of global function fields (with higher-step solvable results for finitely generated fields of Kronecker dimension \(d\) announced by Sa\"{\i}di for \(m \ge 3 + [3d(d+1)/2]\) in \cite{Sadi2020}). Subsequently, Akio Tamagawa explicitly announced joint results with Mohamed Sa\"{\i}di stating that \(m \ge 2\) already suffices for weak bi-anabelian reconstruction of global function fields in his June 2021 lecture \cite[\S{}5, Theorem 1(i), pp. 19--20]{Tamagawa2021} (outlining a proof via local decomposition groups in \(G_K^{\mathrm{ab}}\), the cyclotomic character, and \cite{CornelissendeSmitLiMarcolliSmit2019}) and again for both global function fields and number fields at \(m \ge 2\) (as well as finitely generated fields at \(m \ge 9\)) in \cite[p. 2625]{Tamagawa2024}. While these announcements establish priority for the metabelian rigidity statement, to our knowledge, a complete published proof for global function fields has not yet appeared.

The contribution of the present paper is to provide a complete and independent \textbf{Jacobian-theoretic} proof of the Sa\"{\i}di--Tamagawa metabelian reconstruction theorem for global function fields (Theorem 1.1 and Corollary 1.3), together with functorial group-theoretic reconstruction of constant-field towers, full \(\ell\)-adic Tate modules \(T_\ell(J_E)\), exact arithmetic Frobenius, and all Dirichlet \(L\)-series (Theorem 1.2), with no restriction on the characteristic \(p\), constant field \(\mathbb{F}_q\), or genus \(g_K\). Unlike the local decomposition-group framework outlined in \cite[p. 20]{Tamagawa2021} and developed for number fields in \cite{SadiTamagawa2022}, our proof never reconstructs local decomposition or inertia subgroups at all; instead, it recovers Jacobians, Frobenius orientation, and Dirichlet \(L\)-series directly from the global constant-field action inside \(G_K^2\).

\begin{stmt}{Theorem 1.1}[{Metabelian Neukirch--Uchida Theorem for Global Function Fields; announced in \cite{Tamagawa2021}; \cite{Tamagawa2024}}]
\textit{Let \(K\) and \(L\) be global function fields. If there exists a topological group isomorphism}
\[\Phi : G_K^2 \xrightarrow{\;\sim\;} G_L^2\]
\textit{between their maximal metabelian absolute Galois groups, then \(K\) and \(L\) are isomorphic as fields.}
\end{stmt}

Theorem 1.1 follows from a stronger group-theoretic reconstruction theorem from \(G_K^2\) alone, which recovers the arithmetic invariants, the constant-field extension together with its exact arithmetic Frobenius generator, the \(\ell\)-adic Tate modules of the Jacobians of all finite abelian covers, and every Dirichlet \(L\)-series of \(K\).

To state this precisely, let \(\mathcal{U}(G_K^2)\) denote the lattice of open subgroups \(U \subset G_K^2\) containing the closed commutator subgroup \([G_K^2, G_K^2]\); by Galois theory, \(U \mapsto E := K_2^U\) is an inclusion-reversing bijection between \(\mathcal{U}(G_K^2)\) and the set of finite abelian extensions \(E/K\) inside \(K^{\mathrm{ab}}\). For each \(E/K\), let \(X_E\) be the smooth projective geometrically connected curve over its exact constant field \(\mathbb{F}_{q_E}\) with function field \(E\), let \(g_E := g(X_E)\) be its genus, and let \(J_E := \operatorname{Jac}(X_E)\) be its Jacobian variety over \(\mathbb{F}_{q_E}\). Let \(\mathrm{Frob}_{q_K} \in \widehat{\Gamma}_K := \operatorname{Gal}(K\overline{\mathbb{F}}_{q_K} / K) \cong \hat{\mathbb{Z}}\) denote the arithmetic Frobenius automorphism acting as \(x \mapsto x^{q_K}\) on \(\overline{\mathbb{F}}_{q_K}\) and trivially on \(K\). For every continuous finite-order character \(\chi : G_K^{\mathrm{ab}} \to \mathbb{C}^\times\), let
\[L_K(s, \chi) := \prod_{\substack{v \in |X_K| \\ \chi(I_v) = 1}} \frac{1}{1 - \chi(\mathrm{Frob}_v) \, q_K^{-s \deg_K(v)}} \qquad (\operatorname{Re}(s) > 1)\]
denote its Dirichlet \(L\)-series, where \(|X_K|\) is the set of closed points (places) of \(X_K\), \(\deg_K(v) := [\mathbb{F}_{q_v} : \mathbb{F}_{q_K}]\), \(I_v \subset G_K^{\mathrm{ab}}\) is the inertia subgroup at \(v\), and \(\mathrm{Frob}_v \in G_K^{\mathrm{ab}} / I_v\) is the arithmetic Frobenius at \(v\).

\begin{stmt}{Theorem 1.2}[{Group-Theoretic Reconstruction from \(G_K^2\)}]
\textit{Let \(K\) and \(L\) be global function fields, and let \(\Phi : G_K^2 \xrightarrow{\sim} G_L^2\) be any topological group isomorphism. Denote by \(\Phi^{\mathrm{ab}} : G_K^{\mathrm{ab}} \xrightarrow{\sim} G_L^{\mathrm{ab}}\) the induced topological isomorphism on abelianizations. Then:}

\begin{enumerate}
\item
  \textit{(Characteristic and constant-field cardinality) \(p_K = p_L =: p\) and \(q_K = q_L =: q\).}
\item
  \textit{(Full constant-field extension and arithmetic Frobenius) \(\Phi\) maps the closed normal subgroup \(H_K^{\mathrm{full}} := \operatorname{Gal}(K_2 / K\overline{\mathbb{F}}_q)\) onto \(H_L^{\mathrm{full}} := \operatorname{Gal}(L_2 / L\overline{\mathbb{F}}_q)\), and the induced isomorphism \(\widehat{\Phi} : \widehat{\Gamma}_K = \operatorname{Gal}(K\overline{\mathbb{F}}_q/K) \xrightarrow{\sim} \widehat{\Gamma}_L = \operatorname{Gal}(L\overline{\mathbb{F}}_q/L)\) satisfies}
  \[\widehat{\Phi}(\mathrm{Frob}_{q_K}) = \mathrm{Frob}_{q_L}.\]
\item
  \textit{(Genera, constant fields, \(\ell\)-adic Tate modules, and zeta functions of all finite abelian covers) For every \(U_E \in \mathcal{U}(G_K^2)\) corresponding to a finite abelian extension \(E/K\), letting \(E'/L\) be the finite abelian extension corresponding to \(\Phi(U_E) \in \mathcal{U}(G_L^2)\), we have \(q_E = q_{E'}\), \(g_E = g_{E'}\), a canonical \(\operatorname{Gal}(E\overline{\mathbb{F}}_q/K)\)-equivariant isomorphism of \(\ell\)-adic Tate modules \(T_\ell(J_E) \xrightarrow{\sim} T_\ell(J_{E'})\) for every prime \(\ell \neq p\) compatible with \(\Phi\), and equality of Hasse--Weil zeta functions \(Z_{X_E}(T) = Z_{X_{E'}}(T)\).}
\item
  \textit{(Exact preservation of all Dirichlet \(L\)-series) For every continuous finite-order character \(\chi : G_L^{\mathrm{ab}} \to \mathbb{C}^\times\),}
  \[L_K(s, \chi \circ \Phi^{\mathrm{ab}}) = L_L(s, \chi).\]
\end{enumerate}
\end{stmt}

Once Theorem 1.2(4) is established, Theorem 1.1 follows immediately from \cite[Theorem 3.1 and Proposition 8.1]{CornelissendeSmitLiMarcolliSmit2019}. Since \(G_K^2 = G_K^m / (G_K^m)^{(2)}\) is a characteristic quotient of \(G_K^m\) for every \(m \ge 2\), we also obtain unconditional \(m\)-step solvable rigidity for all \(m \ge 2\).

\begin{stmt}{Corollary 1.3}[{\(m\)-Step Solvable Neukirch--Uchida for Global Function Fields}]
\textit{Let \(K\) and \(L\) be global function fields and let \(m \ge 2\) be any integer. If \(G_K^m \cong G_L^m\) as profinite groups, then \(K \cong L\) as fields.}
\end{stmt}

\subsection*{Overview of the Proof}

Our proof bypasses local decomposition-group reconstruction in \(G_K^2\) altogether (in contrast to the decomposition-group approach of \cite{SadiTamagawa2022}; \cite{Tamagawa2021}) and instead exploits the global arithmetic geometry of constant-field towers and Jacobians directly inside \(G_K^2\):

\begin{enumerate}
\item
  \textbf{Stage I (Section 3):} From global class field theory and F. K. Schmidt's theorem on degree-\(1\) divisors, \(\operatorname{Hom}_{\mathrm{cont}}(G_K^{\mathrm{ab}}, \mathbb{Z}_\ell)\) has \(\mathbb{Z}_\ell\)-rank \(1\) for every prime \(\ell \neq p\) and infinite rank for \(\ell = p\) (via the principal unit groups \(U_v^{(1)} \cong \mathbb{Z}_p^{\mathbb{N}}\)). This recovers \(p\) and, for every finite abelian extension \(E/K\), the prime-to-\(p\) constant-field extension \(E_\infty := E\overline{\mathbb{F}}_{q_E}^{(p')} \subset K^{\mathrm{ab}}\) together with \(\Gamma_E := \operatorname{Gal}(E_\infty/E) \cong \hat{\mathbb{Z}}^{(p')}\).
\item
  \textbf{Stage II (Section 4):} Because \(E_\infty \subset K^{\mathrm{ab}}\), we have \(G_{E_\infty}^{\mathrm{ab}} = \operatorname{Gal}(K_2/E_\infty)^{\mathrm{ab}}\) directly inside \(G_K^2\). For every prime \(\ell \neq p\), inflation--restriction and Kummer theory over \(E\overline{\mathbb{F}}_q\) place the Pontryagin dual \(M_{E,\ell}^\vee = H^1(E_\infty, \mathbb{Q}_\ell/\mathbb{Z}_\ell)\) in a canonical exact sequence of \(\Gamma_E\)-modules
  \[0 \longrightarrow J_{E,\ell}^{(p')} \longrightarrow M_{E,\ell}^\vee \longrightarrow Q_{E,\ell}^{(p')} \longrightarrow 0,\]
  where \(J_{E,\ell}^{(p')} = (J_E(\overline{\mathbb{F}}_q)[\ell^\infty](-1))^{\mathbb{Z}_p}\) and \(Q_{E,\ell}^{(p')} = (\mathrm{Div}^0(X_{E,\overline{\mathbb{F}}_q}) \otimes (\mathbb{Q}_\ell/\mathbb{Z}_\ell)(-1))^{\mathbb{Z}_p}\). For any topological generator \(\gamma_E \in \Gamma_E\), we isolate the cyclotomic value \(c_0(E, \gamma_E) = \chi_\ell(\gamma_E^{e_\ell})^{-1}\) as the unique element of \(1 + \ell\mathbb{Z}_\ell\) (resp. \(1 + 4\mathbb{Z}_2\) for \(\ell = 2\)) whose \(\ell\)-divisible eigenspace in \(M_{E,\ell}^\vee\) has infinite \(\mathbb{Z}_\ell\)-corank (using twisted \(\widehat{\Gamma}_{E,p}\)-invariant orbit sums when \(\chi_\ell(\widehat{\Gamma}_{E,p}) \neq 1\)). Without assuming any \(\Gamma_E\)-equivariant splitting of the exact sequence above, the Weil conjectures and Nakayama's lemma in the product topology on \(\prod_v D_v^\vee\) characterize \(J_{E,\ell}^{(p')}\) \emph{integrally} and canonically as the unique largest \(\Gamma_E\)-stable, \(\ell\)-divisible, cofinitely generated weight-\(1\) (cyclotomic-avoiding) subgroup of \(M_{E,\ell}^\vee\). Crucially, for every integer \(n \ge 1\) coprime to \(p\), the closed subgroup \(\mathbb{Z}_p \times \Gamma_E^n \subset \hat{\mathbb{Z}}\) equals \(\overline{\langle \mathrm{Frob}_{q_E}^n \rangle}\), so Weil-pairing duality yields \(|(J_{E,\ell}^{(p')})^{\Gamma_E^n}| = |J_E(\mathbb{F}_{q_E^n})(\ell)|\) \emph{before} the \(p\)-part of the constant-field extension is known. Multiplying over all \(\ell \neq p\) and verifying that the \(p\)-part \(|J_E(\mathbb{F}_{q_E^n})(p)|\) is strictly constant for all sufficiently large primes \(n\), we recover the exact invariant \(A(E) := \lim_{n \to \infty,\, n \text{ prime}} |J_E(\mathbb{F}_{q_E^n})|^{(p')\, 1/n} = q_E^{g_E}\).
\item
  \textbf{Stage III (Section 5):} In any geometric \(\mathbb{Z}_p\)-tower \(F_k/F_0\) of global function fields of characteristic \(p\), at least one place ramifies infinitely (as \(\mathrm{Pic}^0(X_{F_0})\) is finite). By the Hasse--Arf theorem and the elementary abelian \(p\)-group bound \(|G^u / G^{u+}| \le p\) for cyclic local \(p\)-extensions, the upper ramification jumps \(1 \le u_1 < u_2 < \cdots\) are strictly increasing positive integers (\(u_n \ge n\)). The conductor--discriminant formula and Riemann--Hurwitz then force \(g_{F_k} / p^k \to +\infty\), whereas along the constant-field \(\mathbb{Z}_p\)-extension \(K\overline{\mathbb{F}}_q^{(p)}/K\) the normalized growth \(\log A(F_0 E_k) / p^k\) is eventually constant. This uniquely isolates \(K\overline{\mathbb{F}}_q^{(p)}\), hence the full constant-field extension \(K\overline{\mathbb{F}}_q\), the full Tate modules \(T_\ell(J_E)\) (by the same maximal weight-\(1\) characterization on \(H^1(E\overline{\mathbb{F}}_q, \mathbb{Q}_\ell/\mathbb{Z}_\ell)\)), the genera \(g_E\), and the exact constant-field sizes \(q_E\). We then recover \(\mathrm{Frob}_q^{(p')}\) via \(\ell\)-adic logarithms of \(c_0(K, \gamma_K)\), construct an explicit geometric abelian extension \(E/K\) with \(p \nmid g_E\) (valid for all \(p\) and all \(q\), including \(q = 2\)), and recover \(\mathrm{Frob}_q^{(p)} \bmod p^e\) for every \(e \ge 1\) from the Weil-pairing determinant \(\det(\rho_\ell(\tau) \mid T_\ell(J_E)) \equiv q^{u_p g_E} \pmod{\ell}\) at any prime \(\ell \mid \Phi_{p^e}(q)\).
\item
  \textbf{Stage IV (Section 6):} For every non-constant finite-order character \(\chi : G_K^{\mathrm{ab}} \to \mathbb{C}^\times\) cutting out \(E/K\), projectivity of \(\widehat{\Gamma}_K \cong \hat{\mathbb{Z}}\) splits \(1 \to C_{\mathrm{geom}} \to \Delta_E \to \widehat{\Gamma}_K \to 1\), reducing to a smooth projective geometrically connected curve \(X_F / \mathbb{F}_q\) on which the finite cyclic group \(C_{\mathrm{geom}}\) acts faithfully by \(\mathbb{F}_q\)-automorphisms, twisted by a constant-field scalar. Applying the Grothendieck--Lefschetz trace formula to \(\sigma \circ F_{q^r}\) on \(X_F\) and averaging over \(\sigma \in C_{\mathrm{geom}}\) gives the exact polynomial identity
  \[\iota\bigl(L_K(T, \chi)\bigr) = \det\Bigl(1 - T \cdot \iota(\chi(\tilde{\varphi})) \cdot \rho_\ell(\tilde{\varphi}) \;\Big|\; V_\ell(J_E)[\iota \circ \chi_{\mathrm{geom}}^{-1}]\Bigr)\]
  for any prime \(\ell \neq p\) with \(\ell \equiv 1 \pmod{\operatorname{ord}(\chi)}\) and any embedding \(\iota : \mathbb{Q}(\mu_{\operatorname{ord}(\chi)}) \hookrightarrow \mathbb{Q}_\ell\), matching both unramified and ramified Euler factors simultaneously. This proves Theorem 1.2(4), and \cite[Theorem 3.1 and Proposition 8.1]{CornelissendeSmitLiMarcolliSmit2019} completes the proof of Theorem 1.1.
\end{enumerate}

\section{Preliminaries and Notation}

Throughout this paper, a \emph{global function field} \(K\) is a finitely generated field of transcendence degree \(1\) over a finite field. Its exact field of constants \(\mathbb{F}_{q_K}\) is the algebraic closure of its prime field \(\mathbb{F}_{p_K}\) inside \(K\), where \(p_K = \operatorname{char}(K)\) and \(q_K = p_K^{f_K}\) (\(f_K \ge 1\)). We denote by \(X_K\) the unique smooth projective geometrically connected curve over \(\mathbb{F}_{q_K}\) with function field \(K\), by \(|X_K|\) the set of closed points (places) of \(X_K\), by \(g_K := g(X_K) \ge 0\) its genus, and by \(J_K := \operatorname{Jac}(X_K)\) its Jacobian variety over \(\mathbb{F}_{q_K}\).

Fix a separable closure \(K^{\mathrm{sep}}\) of \(K\), and let \(\overline{\mathbb{F}}_{q_K}\) be the algebraic closure of \(\mathbb{F}_{q_K}\) inside \(K^{\mathrm{sep}}\). Let \(K^{\mathrm{ab}} \subset K^{\mathrm{sep}}\) be the maximal abelian extension of \(K\), and let \(K_2 := (K^{\mathrm{ab}})^{\mathrm{ab}} \subset K^{\mathrm{sep}}\) be the maximal metabelian (2-step solvable) extension of \(K\), with Galois group \(G_K^2 = \operatorname{Gal}(K_2 / K)\).

We record a basic Galois-theoretic property of \(G_K^2\) that will be used repeatedly.

\begin{stmt}{Lemma 2.1}[{Abelianizations of Subgroups Containing \([G_K^2, G_K^2]\)}]
\textit{Let \(F\) be any (finite or infinite) subextension of \(K^{\mathrm{ab}} / K\), and let \(H_F := \operatorname{Gal}(K_2 / F) \subset G_K^2\) be the corresponding closed normal subgroup containing \([G_K^2, G_K^2]\). Then \(F^{\mathrm{ab}} \subset K_2\), and the natural projection induces a canonical isomorphism of profinite groups}
\[H_F^{\mathrm{ab}} := H_F / \overline{[H_F, H_F]} \xrightarrow{\;\sim\;} G_F^{\mathrm{ab}} = \operatorname{Gal}(F^{\mathrm{ab}} / F),\]
\textit{which is equivariant for the conjugation action of \(G_K^2 / H_F = \operatorname{Gal}(F / K)\) on \(H_F^{\mathrm{ab}}\) and the natural Galois conjugation action on \(G_F^{\mathrm{ab}}\).}
\end{stmt}

\begin{proof}[Proof]
Let \(M / F\) be any finite abelian extension inside \(K^{\mathrm{sep}}\). Since \(F \subset K^{\mathrm{ab}}\), the compositum \(M \cdot K^{\mathrm{ab}}\) is an abelian extension of \(K^{\mathrm{ab}}\) (as \(\operatorname{Gal}(M \cdot K^{\mathrm{ab}} / K^{\mathrm{ab}})\) embeds into \(\operatorname{Gal}(M/F)\)). Hence \(M \cdot K^{\mathrm{ab}} \subset (K^{\mathrm{ab}})^{\mathrm{ab}} = K_2\), so \(M \subset K_2\). As this holds for every finite abelian extension \(M/F\), we obtain \(F^{\mathrm{ab}} \subset K_2\). Consequently, the maximal abelian quotient of \(H_F = \operatorname{Gal}(K_2 / F)\) is \(\operatorname{Gal}(F^{\mathrm{ab}} / F) = G_F^{\mathrm{ab}}\). Because \(H_F\) is normal in \(G_K^2\), the closed commutator subgroup \(\overline{[H_F, H_F]}\) is characteristic in \(H_F\) and hence normal in \(G_K^2\), so the conjugation action of \(G_K^2\) on \(H_F\) descends to an action of \(G_K^2 / H_F = \operatorname{Gal}(F/K)\) on \(H_F^{\mathrm{ab}}\) agreeing with the standard Galois conjugation action on \(\operatorname{Gal}(F^{\mathrm{ab}}/F)\).
\end{proof}

For any profinite group \(G\) and any prime \(\ell\), we write \(G(\ell)\) for the maximal pro-\(\ell\) quotient of \(G\). If \(G\) is abelian, \(G(\ell)\) is canonically isomorphic to the \(\ell\)-Sylow subgroup of \(G\). For any discrete \(\ell\)-primary torsion abelian group \(A\), we denote by \(A_{\mathrm{div}}\) its \textbf{maximal \(\ell\)-divisible subgroup}, namely the sum (equivalently, union) of all \(\ell\)-divisible subgroups of \(A\) (equivalently, the sum of the images of all group homomorphisms \(\mathbb{Q}_\ell / \mathbb{Z}_\ell \to A\)). Recall that \(A_{\mathrm{div}} \cong (\mathbb{Q}_\ell / \mathbb{Z}_\ell)^{\oplus r}\) for a uniquely determined cardinal \(r = \operatorname{corank}_{\mathbb{Z}_\ell}(A)\), called the \(\mathbb{Z}_\ell\)-corank of \(A\), and that \(A\) is \textbf{cofinitely generated} over \(\mathbb{Z}_\ell\) if and only if its Pontryagin dual \(A^\vee := \operatorname{Hom}(A, \mathbb{Q}_\ell/\mathbb{Z}_\ell)\) is a finitely generated \(\mathbb{Z}_\ell\)-module; in particular, a discrete \(\ell\)-primary torsion group \(S\) is both \(\ell\)-divisible and cofinitely generated if and only if \(S \cong (\mathbb{Q}_\ell/\mathbb{Z}_\ell)^r\) for some finite integer \(r \ge 0\), equivalently \(S^\vee \cong \mathbb{Z}_\ell^r\) is a finitely generated free \(\mathbb{Z}_\ell\)-module.

We also recall the structure of the id\`ele class group \(C_K := \mathbb{A}_K^\times / K^\times\) of a global function field \(K\) \cite[Chapter VIII]{ArtinTate2009}; \cite[Chapter XIII]{Weil1974}; \cite{Rosen2002}. For each place \(v \in |X_K|\), let \(K_v\) be the completion of \(K\) at \(v\), \(\mathcal{O}_v\) its valuation ring, \(\mathfrak{m}_v\) its maximal ideal, \(\mathbb{F}_{q_v} = \mathcal{O}_v / \mathfrak{m}_v\) its residue field (with \(q_v = q_K^{\deg_K(v)}\)), and \(U_v^{(1)} := 1 + \mathfrak{m}_v\) its group of principal units, so that \(\mathcal{O}_v^\times \cong \mathbb{F}_{q_v}^\times \times U_v^{(1)}\). The id\`ele degree map \(\deg_K : \mathbb{A}_K^\times \to \mathbb{Z}\), \((x_v)_v \mapsto \sum_v v(x_v) \deg_K(v)\), vanishes on \(K^\times\) by the product formula and is surjective by F. K. Schmidt's theorem on the existence of degree-\(1\) divisors over finite fields \cite[Corollary 5.1.11]{Stichtenoth2009}; \cite[Chapter 5]{Rosen2002}. Writing \(C_K^0 := \ker(\deg_K : C_K \to \mathbb{Z})\), we have the exact sequences of topological abelian groups
\[1 \longrightarrow C_K^0 \longrightarrow C_K \xrightarrow{\;\deg_K\;} \mathbb{Z} \longrightarrow 0,\]
\[1 \longrightarrow \mathbb{F}_{q_K}^\times \longrightarrow \prod_{v \in |X_K|} \mathcal{O}_v^\times \longrightarrow C_K^0 \longrightarrow \mathrm{Pic}^0(X_K) \longrightarrow 0,\]
where \(\mathrm{Pic}^0(X_K) = J_K(\mathbb{F}_{q_K})\) is finite and \(C_K^0\) is compact (hence profinite). By global class field theory \cite[Chapter VIII]{ArtinTate2009}; \cite[Chapter XIII]{Weil1974}, the Artin reciprocity homomorphism \(\mathrm{rec}_K : C_K \to G_K^{\mathrm{ab}}\) is injective with dense image, maps \(C_K^0\) isomorphically onto \(\operatorname{Gal}(K^{\mathrm{ab}} / K\overline{\mathbb{F}}_{q_K})\), and induces a topological isomorphism
\[\widehat{C_K} \cong C_K^0 \times \hat{\mathbb{Z}} \xrightarrow{\;\sim\;} G_K^{\mathrm{ab}},\]
under which the projection \(G_K^{\mathrm{ab}} \twoheadrightarrow \hat{\mathbb{Z}}\) is the canonical restriction map \(G_K^{\mathrm{ab}} \twoheadrightarrow \widehat{\Gamma}_K = \operatorname{Gal}(K\overline{\mathbb{F}}_{q_K}/K)\) taking any uniformizer \(\pi_v\) at \(v \in |X_K|\) to \(\mathrm{Frob}_{q_K}^{\deg_K(v)}\).

Throughout this paper, we use the arithmetic Frobenius convention for both \(\mathrm{Frob}_{q_K}\) and Dirichlet \(L\)-series: for every continuous finite-order character \(\chi : G_K^{\mathrm{ab}} \to \mathbb{C}^\times\), we set
\[L_K(T, \chi) := \prod_{\substack{v \in |X_K| \\ \chi(I_v) = 1}} \frac{1}{1 - \chi(\mathrm{Frob}_v) \, T^{\deg_K(v)}} \in \mathbb{C}[[T]], \qquad L_K(s, \chi) := L_K(q_K^{-s}, \chi).\]
Note that replacing \(\chi\) by \(\chi^{-1}\) exchanges the arithmetic and geometric Frobenius conventions and is an involution commuting with every topological group isomorphism \(\Phi^{\mathrm{ab}} : G_K^{\mathrm{ab}} \xrightarrow{\sim} G_L^{\mathrm{ab}}\), so the preservation statement \(L_K(s, \chi \circ \Phi^{\mathrm{ab}}) = L_L(s, \chi)\) for all \(\chi\) is independent of the Frobenius convention and matches the definition in \cite[\S{}2]{CornelissendeSmitLiMarcolliSmit2019}.

\section{\texorpdfstring{Stage I: Characteristic \(p\) and Prime-to-\(p\) Constant-Field Extensions}{Stage I: Characteristic p and Prime-to-p Constant-Field Extensions}}

We first recover the characteristic \(p_K\) and the prime-to-\(p_K\) constant-field extension of every finite abelian extension \(E/K\) purely from \(G_K^2\).

\begin{stmt}{Proposition 3.1}[{Group-Theoretic Recovery of Characteristic \(p_K\)}]
\textit{Let \(K\) be a global function field of characteristic \(p = p_K\), and let \(\ell\) be any prime number.}

\begin{enumerate}
\item
  \textit{If \(\ell \neq p\), then \(\operatorname{Hom}_{\mathrm{cont}}(G_K^{\mathrm{ab}}, \mathbb{Z}_\ell) \cong \mathbb{Z}_\ell\) has \(\mathbb{Z}_\ell\)-rank \(1\), and the intersection}
  \[\bigcap_{\phi \in \operatorname{Hom}_{\mathrm{cont}}(G_K^{\mathrm{ab}}, \mathbb{Z}_\ell)} \ker(\phi)\]
  \textit{coincides with \(\operatorname{Gal}(K^{\mathrm{ab}} / K \cdot \overline{\mathbb{F}}_{q_K}^{(\ell)})\), where \(\overline{\mathbb{F}}_{q_K}^{(\ell)}\) denotes the unique \(\mathbb{Z}_\ell\)-extension of \(\mathbb{F}_{q_K}\) inside \(\overline{\mathbb{F}}_{q_K}\).}
\item
  \textit{If \(\ell = p\), then \(\operatorname{Hom}_{\mathrm{cont}}(G_K^{\mathrm{ab}}, \mathbb{Z}_p)\) has infinite \(\mathbb{Z}_p\)-rank (in particular, \(\mathbb{Z}_p\)-rank strictly greater than \(1\)).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
By the global class field theory decomposition \(G_K^{\mathrm{ab}} \cong C_K^0 \times \widehat{\Gamma}_K\) with \(\widehat{\Gamma}_K = \operatorname{Gal}(K\overline{\mathbb{F}}_{q_K}/K) \cong \hat{\mathbb{Z}}\), we have
\[\operatorname{Hom}_{\mathrm{cont}}(G_K^{\mathrm{ab}}, \mathbb{Z}_\ell) \cong \operatorname{Hom}_{\mathrm{cont}}(C_K^0, \mathbb{Z}_\ell) \oplus \operatorname{Hom}_{\mathrm{cont}}(\widehat{\Gamma}_K, \mathbb{Z}_\ell),\]
and \(\operatorname{Hom}_{\mathrm{cont}}(\widehat{\Gamma}_K, \mathbb{Z}_\ell) \cong \mathbb{Z}_\ell\) for every prime \(\ell\), with intersection of kernels equal to \(\operatorname{Gal}(K\overline{\mathbb{F}}_{q_K} / K \cdot \overline{\mathbb{F}}_{q_K}^{(\ell)})\).

Suppose first that \(\ell \neq p\), and let \(\phi : C_K^0 \to \mathbb{Z}_\ell\) be any continuous homomorphism. Let \(I_K := \operatorname{im}(\prod_{v \in |X_K|} \mathcal{O}_v^\times \to C_K^0)\), and consider the composite \(\tilde{\phi} : \prod_v \mathcal{O}_v^\times \to C_K^0 \xrightarrow{\phi} \mathbb{Z}_\ell\). For each place \(v \in |X_K|\), \(\mathcal{O}_v^\times \cong \mathbb{F}_{q_v}^\times \times U_v^{(1)}\). Because \(U_v^{(1)}\) is a pro-\(p\) group and \(\mathbb{Z}_\ell\) is a pro-\(\ell\) group with \(\ell \neq p\), every continuous homomorphism \(U_v^{(1)} \to \mathbb{Z}_\ell\) is trivial; hence \(\tilde{\phi}\) vanishes on the closed subgroup \(\prod_v U_v^{(1)}\). On the quotient \(\prod_v \mathbb{F}_{q_v}^\times\), every element of the direct sum \(\bigoplus_v \mathbb{F}_{q_v}^\times\) has finite order, whereas \(\mathbb{Z}_\ell\) is torsion-free; hence \(\tilde{\phi}\) vanishes on \(\bigoplus_v \mathbb{F}_{q_v}^\times\). Since \(\bigoplus_v \mathbb{F}_{q_v}^\times\) is dense in the product topology on \(\prod_v \mathbb{F}_{q_v}^\times\) and \(\tilde{\phi}\) is continuous, \(\tilde{\phi} = 0\) identically, so \(\phi\) vanishes on \(I_K\). Finally, the quotient \(C_K^0 / I_K \cong \mathrm{Pic}^0(X_K)\) is finite, and \(\mathbb{Z}_\ell\) is torsion-free, whence \(\phi = 0\) on all of \(C_K^0\). Therefore \(\operatorname{Hom}_{\mathrm{cont}}(G_K^{\mathrm{ab}}, \mathbb{Z}_\ell) = \operatorname{Hom}_{\mathrm{cont}}(\widehat{\Gamma}_K, \mathbb{Z}_\ell) \cong \mathbb{Z}_\ell\), and the intersection of kernels of all continuous homomorphisms \(G_K^{\mathrm{ab}} \to \mathbb{Z}_\ell\) is precisely \(\operatorname{Gal}(K^{\mathrm{ab}} / K \cdot \overline{\mathbb{F}}_{q_K}^{(\ell)})\).

Suppose now that \(\ell = p\). Because \(|\mathbb{F}_{q_K}^\times| = q_K - 1\) is coprime to \(p\), the kernel \(\mathbb{F}_{q_K}^\times\) of \(\prod_v \mathcal{O}_v^\times \to C_K^0\) intersects the pro-\(p\) subgroup \(U^{(1)} := \prod_v U_v^{(1)}\) trivially. Thus \(U^{(1)}\) embeds as a closed subgroup of the pro-\(p\) Sylow subgroup \(C_K^0(p)\) with finite cokernel \(C_K^0(p) / U^{(1)} \cong \mathrm{Pic}^0(X_K)(p)\) of finite order \(m := |\mathrm{Pic}^0(X_K)(p)|\). Fix any place \(v_0 \in |X_K|\). Since \(K_{v_0} \cong \mathbb{F}_{q_{v_0}}((T))\) is a local field of characteristic \(p\), its principal unit group \(U_{v_0}^{(1)}\) is a free abelian pro-\(p\) group of countably infinite rank (specifically, \(U_{v_0}^{(1)} \cong \prod_{p \nmid k,\, k \ge 1} \mathbb{Z}_p^{\,[\mathbb{F}_{q_{v_0}} : \mathbb{F}_p]}\), generated topologically by \(1 + \alpha T^k\) as \(\alpha\) runs over an \(\mathbb{F}_p\)-basis of \(\mathbb{F}_{q_{v_0}}\) and \(k \ge 1\) runs over integers prime to \(p\); see \cite[Chapter II, Proposition 5.7]{Neukirch1999}). For any integer \(r \ge 1\), choose a continuous surjection \(\pi_r : U_{v_0}^{(1)} \twoheadrightarrow \mathbb{Z}_p^r\), and define a continuous homomorphism
\[\psi_r : C_K^0(p) \xrightarrow{\;\times m\;} U^{(1)} \xrightarrow{\;\mathrm{pr}_{v_0}\;} U_{v_0}^{(1)} \xrightarrow{\;\pi_r\;} \mathbb{Z}_p^r.\]
Because \(m \cdot C_K^0(p) \subset U^{(1)}\) and \(\mathrm{pr}_{v_0}\) is surjective, the image of \(\psi_r\) contains \(m \mathbb{Z}_p^r\), which has finite index in \(\mathbb{Z}_p^r\). Composing \(\psi_r\) with the continuous projection \(G_K^{\mathrm{ab}} \twoheadrightarrow C_K^0(p)\) associated to a chosen splitting of the degree sequence (from a degree-\(1\) id\`ele class) and the \(r\) coordinate projections \(\mathbb{Z}_p^r \to \mathbb{Z}_p\) yields \(r\) \(\mathbb{Z}_p\)-linearly independent elements of \(\operatorname{Hom}_{\mathrm{cont}}(G_K^{\mathrm{ab}}, \mathbb{Z}_p)\). Since \(r \ge 1\) is arbitrary, \(\operatorname{Hom}_{\mathrm{cont}}(G_K^{\mathrm{ab}}, \mathbb{Z}_p)\) has infinite \(\mathbb{Z}_p\)-rank.
\end{proof}

For any global function field \(E\) of characteristic \(p\), let \(\overline{\mathbb{F}}_{q_E}^{(p')} := \prod_{\ell \neq p} \overline{\mathbb{F}}_{q_E}^{(\ell)} \subset \overline{\mathbb{F}}_{q_E}\) be the maximal prime-to-\(p\) algebraic extension of \(\mathbb{F}_{q_E}\) (equivalently, the union of \(\mathbb{F}_{q_E^n}\) over all integers \(n \ge 1\) coprime to \(p\)), and write
\[E_\infty := E \cdot \overline{\mathbb{F}}_{q_E}^{(p')}, \qquad \Gamma_E := \operatorname{Gal}(E_\infty / E) \cong \hat{\mathbb{Z}}^{(p')} := \prod_{\ell \neq p} \mathbb{Z}_\ell.\]
Note that if \(E/K\) is a finite abelian extension, then \(\overline{\mathbb{F}}_{q_E}^{(p')} = \overline{\mathbb{F}}_{q_K}^{(p')} \cdot \mathbb{F}_{q_E}\), so \(E_\infty = E \cdot \overline{\mathbb{F}}_{q_K}^{(p')} \subset K^{\mathrm{ab}}\).

\begin{stmt}{Corollary 3.2}[{Canonical Recovery of \(p\) and \(E_\infty\) for All Finite Abelian \(E/K\)}]
\textit{Let \(K\) be a global function field of characteristic \(p\).}

\begin{enumerate}
\item
  \textit{The characteristic \(p\) is uniquely determined by \(G_K^{\mathrm{ab}}\) (hence by \(G_K^2\)) as the unique prime \(\ell\) for which \(\operatorname{rank}_{\mathbb{Z}_\ell}\operatorname{Hom}_{\mathrm{cont}}(G_K^{\mathrm{ab}}, \mathbb{Z}_\ell) > 1\).}
\item
  \textit{For every \(U_E \in \mathcal{U}(G_K^2)\) corresponding to a finite abelian extension \(E/K\), the closed normal subgroup}
  \[H_E^{(p')} := \bigcap_{\ell \neq p} \bigcap_{\phi \in \operatorname{Hom}_{\mathrm{cont}}(U_E, \mathbb{Z}_\ell)} \ker(\phi) \subset U_E\]
  \textit{coincides with \(\operatorname{Gal}(K_2 / E_\infty)\). Consequently, the quotient \(\Gamma_E = U_E / H_E^{(p')} = \operatorname{Gal}(E_\infty / E) \cong \hat{\mathbb{Z}}^{(p')}\) and the abelianization \((H_E^{(p')})^{\mathrm{ab}} = G_{E_\infty}^{\mathrm{ab}}\) (with its conjugation \(\Gamma_E\)-action) are canonically determined by the pair \((G_K^2, U_E)\).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
Part (1) is immediate from Proposition 3.1. For part (2), Lemma 2.1 yields \(U_E^{\mathrm{ab}} = G_E^{\mathrm{ab}}\), so \(\operatorname{Hom}_{\mathrm{cont}}(U_E, \mathbb{Z}_\ell) = \operatorname{Hom}_{\mathrm{cont}}(G_E^{\mathrm{ab}}, \mathbb{Z}_\ell)\) for every prime \(\ell\). Applying Proposition 3.1(1) to the global function field \(E\) and intersecting over all primes \(\ell \neq p\) shows that \(H_E^{(p')} = \operatorname{Gal}(K_2 / E_\infty)\). Since \(E_\infty \subset K^{\mathrm{ab}}\), a second application of Lemma 2.1 gives \((H_E^{(p')})^{\mathrm{ab}} = G_{E_\infty}^{\mathrm{ab}}\) equivariantly for the conjugation action of \(\Gamma_E = U_E / H_E^{(p')}\).
\end{proof}

\section{\texorpdfstring{Stage II: Weight-\(1\) Isolation of \(J_{E,\ell}^{(p')}\) and Prime-to-\(p\) Class Numbers}{Stage II: Weight-1 Isolation of the Prime-to-p Tate Submodule and Prime-to-p Class Numbers}}

Throughout this section, fix a global function field \(K\) of characteristic \(p\), a finite abelian extension \(E/K\) (corresponding to \(U_E \in \mathcal{U}(G_K^2)\)), and a prime \(\ell \neq p\). Set
\[M_{E, \ell} := (H_E^{(p')})^{\mathrm{ab}}(\ell) = G_{E_\infty}^{\mathrm{ab}}(\ell),\]
viewed as a continuous profinite \(\mathbb{Z}_\ell[[\Gamma_E]]\)-module via conjugation in \(U_E\), and let
\[M_{E, \ell}^\vee := \operatorname{Hom}_{\mathrm{cont}}(M_{E, \ell}, \mathbb{Q}_\ell / \mathbb{Z}_\ell) = H^1(E_\infty, \mathbb{Q}_\ell / \mathbb{Z}_\ell)\]
be its discrete Pontryagin dual, equipped with the contragredient left \(\Gamma_E\)-action \((\gamma \cdot f)(h) := f(\gamma^{-1} h \gamma)\).

Let \(\widehat{\Gamma}_E := \operatorname{Gal}(E\overline{\mathbb{F}}_{q_E} / E) \cong \hat{\mathbb{Z}}\), and let
\[\widehat{\Gamma}_{E, p} := \operatorname{Gal}(E\overline{\mathbb{F}}_{q_E} / E_\infty) \cong \mathbb{Z}_p\]
be its pro-\(p\) Sylow subgroup, so that \(\widehat{\Gamma}_E = \widehat{\Gamma}_{E, p} \times \Gamma_E\). Denote by \(\chi_\ell : \widehat{\Gamma}_E \to \mathbb{Z}_\ell^\times\) the \(\ell\)-adic cyclotomic character on \(\mu_{\ell^\infty} \subset \overline{\mathbb{F}}_{q_E}\) (sending \(\mathrm{Frob}_{q_E}\) to \(q_E \in \mathbb{Z}_\ell^\times\)). For any \(\widehat{\Gamma}_E\)-module \(A\) and integer \(r \in \mathbb{Z}\), write \(A(r)\) for its \(r\)-th Tate twist (on which \(\sigma \in \widehat{\Gamma}_E\) acts as \(\chi_\ell(\sigma)^r\) times its action on \(A\)).

\begin{stmt}{Proposition 4.1}[{Exact Sequence for \(M_{E, \ell}^\vee\)}]
\textit{There is a canonical short exact sequence of discrete \(\Gamma_E\)-modules}
\[0 \longrightarrow J_{E, \ell}^{(p')} \longrightarrow M_{E, \ell}^\vee \longrightarrow Q_{E, \ell}^{(p')} \longrightarrow 0,\]
\textit{where}
\[J_{E, \ell}^{(p')} := \Bigl(J_E(\overline{\mathbb{F}}_{q_E})[\ell^\infty](-1)\Bigr)^{\widehat{\Gamma}_{E, p}}, \qquad Q_{E, \ell}^{(p')} := \Bigl(\mathrm{Div}^0(X_{E, \overline{\mathbb{F}}_{q_E}}) \otimes_{\mathbb{Z}} (\mathbb{Q}_\ell / \mathbb{Z}_\ell)(-1)\Bigr)^{\widehat{\Gamma}_{E, p}}.\]
\textit{Moreover, the canonical principal polarization of \(J_E\) and the \(\ell\)-adic Weil pairing induce a canonical \(\widehat{\Gamma}_E\)-equivariant isomorphism of profinite \(\mathbb{Z}_\ell\)-modules}
\[\Psi_E : T_\ell(J_E) \xrightarrow{\;\sim\;} \operatorname{Hom}\bigl(J_E(\overline{\mathbb{F}}_{q_E})[\ell^\infty](-1),\, \mathbb{Q}_\ell / \mathbb{Z}_\ell\bigr).\]
\end{stmt}

\begin{proof}[Proof]
Write \(\overline{k} := \overline{\mathbb{F}}_{q_E}\) and \(\overline{E} := E\overline{k}\). Since \(\widehat{\Gamma}_{E, p} = \operatorname{Gal}(\overline{E} / E_\infty) \cong \mathbb{Z}_p\) is pro-\(p\) and \(\mathbb{Q}_\ell / \mathbb{Z}_\ell\) is an \(\ell\)-primary torsion module with \(\ell \neq p\), we have \(H^i(\widehat{\Gamma}_{E, p}, \mathbb{Q}_\ell/\mathbb{Z}_\ell) = 0\) for all \(i \ge 1\). The inflation--restriction exact sequence for \(1 \to G_{\overline{E}} \to G_{E_\infty} \to \widehat{\Gamma}_{E, p} \to 1\) therefore yields a canonical \(\Gamma_E\)-equivariant isomorphism
\[M_{E, \ell}^\vee = H^1(E_\infty, \mathbb{Q}_\ell/\mathbb{Z}_\ell) \xrightarrow{\;\sim\;} H^1(\overline{E}, \mathbb{Q}_\ell/\mathbb{Z}_\ell)^{\widehat{\Gamma}_{E, p}}.\]

Because \(\ell \neq p\) and \(\mu_{\ell^\infty} \subset \overline{k} \subset \overline{E}\), Kummer theory over \(\overline{E}\) gives canonical \(\widehat{\Gamma}_E\)-equivariant isomorphisms \(H^1(\overline{E}, \mu_{\ell^m}) \cong \overline{E}^\times / (\overline{E}^\times)^{\ell^m}\) for all \(m \ge 1\). Passing to the direct limit over \(m\) yields \(H^1(\overline{E}, \mu_{\ell^\infty}) \cong \overline{E}^\times \otimes_{\mathbb{Z}} (\mathbb{Q}_\ell / \mathbb{Z}_\ell)\). Using the canonical isomorphism \(\mathbb{Q}_\ell / \mathbb{Z}_\ell \cong \mu_{\ell^\infty}(-1)\) of discrete \(\widehat{\Gamma}_E\)-modules, we obtain a canonical \(\widehat{\Gamma}_E\)-equivariant isomorphism
\[H^1(\overline{E}, \mathbb{Q}_\ell / \mathbb{Z}_\ell) \cong \bigl(\overline{E}^\times \otimes_{\mathbb{Z}} (\mathbb{Q}_\ell / \mathbb{Z}_\ell)\bigr)(-1).\]

Now consider the exact divisor sequence on the smooth projective curve \(X_{E, \overline{k}}\):
\[1 \longrightarrow \overline{k}^\times \longrightarrow \overline{E}^\times \xrightarrow{\;\mathrm{div}\;} \mathrm{Div}^0(X_{E, \overline{k}}) \longrightarrow \mathrm{Pic}^0(X_{E, \overline{k}}) \longrightarrow 0.\]
Let \(P := \overline{E}^\times / \overline{k}^\times \subset \mathrm{Div}^0(X_{E, \overline{k}})\). Since \(P\) is torsion-free, \(\mathrm{Tor}_1^{\mathbb{Z}}(P, \mathbb{Q}_\ell/\mathbb{Z}_\ell) = 0\); since \(\overline{k}^\times\) is divisible, \(\overline{k}^\times \otimes_{\mathbb{Z}} (\mathbb{Q}_\ell/\mathbb{Z}_\ell) = 0\). Tensoring \(1 \to \overline{k}^\times \to \overline{E}^\times \to P \to 1\) with \(\mathbb{Q}_\ell/\mathbb{Z}_\ell\) thus yields \(\overline{E}^\times \otimes_{\mathbb{Z}} (\mathbb{Q}_\ell/\mathbb{Z}_\ell) \xrightarrow{\sim} P \otimes_{\mathbb{Z}} (\mathbb{Q}_\ell/\mathbb{Z}_\ell)\). Next, every element of \(\mathrm{Pic}^0(X_{E, \overline{k}}) = J_E(\overline{k})\) is defined over a finite extension of \(\mathbb{F}_{q_E}\) and therefore has finite order; hence \(J_E(\overline{k}) \otimes_{\mathbb{Z}} (\mathbb{Q}_\ell/\mathbb{Z}_\ell) = 0\). From the short exact sequence \(0 \to \mathbb{Z} \to \mathbb{Z}[1/\ell] \to \mathbb{Q}_\ell/\mathbb{Z}_\ell \to 0\), we have \(\mathrm{Tor}_1^{\mathbb{Z}}(J_E(\overline{k}), \mathbb{Q}_\ell/\mathbb{Z}_\ell) \cong J_E(\overline{k})[\ell^\infty]\) canonically as \(\widehat{\Gamma}_E\)-modules, while \(\mathrm{Tor}_1^{\mathbb{Z}}(\mathrm{Div}^0(X_{E, \overline{k}}), \mathbb{Q}_\ell/\mathbb{Z}_\ell) = 0\) because \(\mathrm{Div}^0(X_{E, \overline{k}})\) is free abelian. Tensoring \(0 \to P \to \mathrm{Div}^0(X_{E, \overline{k}}) \to J_E(\overline{k}) \to 0\) with \(\mathbb{Q}_\ell/\mathbb{Z}_\ell\) and twisting by \((-1)\) yields the canonical short exact sequence of discrete \(\widehat{\Gamma}_E\)-modules
\[0 \longrightarrow J_E(\overline{k})[\ell^\infty](-1) \longrightarrow H^1(\overline{E}, \mathbb{Q}_\ell/\mathbb{Z}_\ell) \longrightarrow \mathrm{Div}^0(X_{E, \overline{k}}) \otimes_{\mathbb{Z}} (\mathbb{Q}_\ell/\mathbb{Z}_\ell)(-1) \longrightarrow 0.\]
Since \(\widehat{\Gamma}_{E, p} \cong \mathbb{Z}_p\) is pro-\(p\) and \(J_E(\overline{k})[\ell^\infty](-1)\) is \(\ell\)-primary torsion with \(\ell \neq p\), we have \(H^1(\widehat{\Gamma}_{E, p}, J_E(\overline{k})[\ell^\infty](-1)) = 0\). Taking \(\widehat{\Gamma}_{E, p}\)-invariants therefore preserves exactness and gives the stated short exact sequence of \(\Gamma_E\)-modules.

For the Weil pairing statement, recall that the canonical principal polarization of the Jacobian \(J_E\) \cite[\S{}6]{Milne1986b} and the \(\ell\)-adic Weil pairing \cite[\S{}16]{Milne1986a} induce a nondegenerate, \(\widehat{\Gamma}_E\)-equivariant bilinear pairing \(e_\ell : T_\ell(J_E) \times J_E(\overline{k})[\ell^\infty] \to \mu_{\ell^\infty}\) satisfying \(e_\ell(\sigma x, \sigma y) = \chi_\ell(\sigma) e_\ell(x, y)\) for all \(\sigma \in \widehat{\Gamma}_E\). Twisting the second argument by \((-1)\) yields a bilinear pairing \(T_\ell(J_E) \times J_E(\overline{k})[\ell^\infty](-1) \to \mathbb{Q}_\ell/\mathbb{Z}_\ell\), hence an isomorphism \(\Psi_E : T_\ell(J_E) \xrightarrow{\sim} \operatorname{Hom}(J_E(\overline{k})[\ell^\infty](-1), \mathbb{Q}_\ell/\mathbb{Z}_\ell)\) defined by \(\Psi_E(x)(y \otimes e_{-1}) := e_\ell(x, y) \otimes e_{-1}\). For any \(\sigma \in \widehat{\Gamma}_E\),
\[\begin{aligned} \Psi_E(\sigma x)(y \otimes e_{-1}) &= e_\ell(\sigma x, y) \otimes e_{-1} = \chi_\ell(\sigma) e_\ell(x, \sigma^{-1} y) \otimes e_{-1} \\ &= e_\ell(x, \chi_\ell(\sigma)\sigma^{-1} y) \otimes e_{-1} = \Psi_E(x)\bigl(\sigma^{-1}(y \otimes e_{-1})\bigr), \end{aligned}\]
which equals \((\sigma \cdot \Psi_E(x))(y \otimes e_{-1})\). Thus \(\Psi_E\) is \(\widehat{\Gamma}_E\)-equivariant.
\end{proof}

We next isolate the cyclotomic eigenvalue \(c_0(E, \gamma_E)\) purely group-theoretically from \((M_{E, \ell}^\vee, \Gamma_E)\). Define
\[e_\ell := \begin{cases} \ell - 1 & \text{if } \ell \text{ is odd}, \\ 2 & \text{if } \ell = 2, \end{cases} \qquad U_\ell := \begin{cases} 1 + \ell \mathbb{Z}_\ell & \text{if } \ell \text{ is odd}, \\ 1 + 4 \mathbb{Z}_2 & \text{if } \ell = 2. \end{cases}\]
Note that \(U_\ell \subset \mathbb{Z}_\ell^\times\) is a torsion-free multiplicative group, and for every \(a \in \mathbb{Z}_\ell^\times\) we have \(a^{e_\ell} \in U_\ell\) (for \(\ell = 2\), \(a^2 \equiv 1 \pmod{8}\)). Choose any topological generator \(\gamma_E\) of \(\Gamma_E \cong \hat{\mathbb{Z}}^{(p')}\). Since \(\Gamma_E = \overline{\langle \mathrm{Frob}_{q_E}^{(p')} \rangle}\), we have \(\gamma_E = (\mathrm{Frob}_{q_E}^{(p')})^{u}\) for a unique unit \(u = (u_r)_{r \neq p} \in (\hat{\mathbb{Z}}^{(p')})^\times\). Notice that on the pro-\(\ell\) group \(U_\ell\), the pro-\(p\) factor \(\widehat{\Gamma}_{E, p}\) acts trivially, so
\[\chi_\ell(\gamma_E^{e_\ell}) = \chi_\ell(\mathrm{Frob}_{q_E}^{e_\ell})^{u_\ell} = q_E^{u_\ell e_\ell} \in U_\ell.\]
Set \(c_0(E, \gamma_E) := \chi_\ell(\gamma_E^{e_\ell})^{-1} = q_E^{-u_\ell e_\ell} \in U_\ell\).

\begin{stmt}{Proposition 4.2}[{Recovery of \(c_0(E, \gamma_E)\)}]
\textit{Let \(\gamma_E\) be any topological generator of \(\Gamma_E\). Then:}

\begin{enumerate}
\item
  \textit{For every integer \(d \ge 1\), no eigenvalue \(\lambda \in \overline{\mathbb{Q}}_\ell^\times\) of \(\gamma_E^{e_\ell}\) on \((J_{E, \ell}^{(p')})^\vee \otimes_{\mathbb{Z}_\ell} \overline{\mathbb{Q}}_\ell\) satisfies \(\lambda^d = c_0(E, \gamma_E)^{\pm d}\). In particular, \(\gamma_E^{e_\ell} - c_0(E, \gamma_E)\) acts on \(J_{E, \ell}^{(p')}\) surjectively with finite kernel.}
\item
  \textit{The element \(c_0(E, \gamma_E)\) is the unique element \(c \in U_\ell\) such that the maximal \(\ell\)-divisible subgroup}
  \[\ker\bigl(\gamma_E^{e_\ell} - c \;\big|\; M_{E, \ell}^\vee\bigr)_{\mathrm{div}}\]
  \textit{has infinite \(\mathbb{Z}_\ell\)-corank.}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) Because \(\widehat{\Gamma}_{E, p} \cong \mathbb{Z}_p\) is pro-\(p\) and \(J_E(\overline{\mathbb{F}}_{q_E})[\ell^\infty](-1) \cong (\mathbb{Q}_\ell/\mathbb{Z}_\ell)^{2g_E}\) is \(\ell\)-primary torsion with \(\ell \neq p\), taking \(\widehat{\Gamma}_{E, p}\)-invariants preserves \(\ell\)-divisibility (for any \(x \in J_{E, \ell}^{(p')}\) with \(x = \ell y\) in \(J_E(\overline{\mathbb{F}}_{q_E})[\ell^\infty](-1)\), \(\widehat{\Gamma}_{E, p}\) acts on \(y\) through a finite \(p\)-group quotient of order \(p^r\), and \(\tilde{y} := p^{-r} \sum_{\tau} \tau(y) \in J_{E, \ell}^{(p')}\) satisfies \(\ell \tilde{y} = x\)). Thus \(J_{E, \ell}^{(p')} \cong (\mathbb{Q}_\ell / \mathbb{Z}_\ell)^s\) (\(0 \le s \le 2g_E\)), and by Proposition 4.1 its Pontryagin dual \((J_{E, \ell}^{(p')})^\vee \cong \mathbb{Z}_\ell^s\) is a \(\Gamma_E\)-equivariant direct summand of \(T_\ell(J_E)\) on which \(\widehat{\Gamma}_{E, p}\) acts trivially, so \(\mathrm{Frob}_{q_E}^{(p')}\) agrees with \(\mathrm{Frob}_{q_E}\) on \((J_{E, \ell}^{(p')})^\vee\).

Let \(\lambda \in \overline{\mathbb{Q}}_\ell^\times\) be an eigenvalue of \(\gamma_E^{e_\ell} = (\mathrm{Frob}_{q_E}^{(p')})^{u e_\ell}\) on \((J_{E, \ell}^{(p')})^\vee \otimes_{\mathbb{Z}_\ell} \overline{\mathbb{Q}}_\ell\), corresponding to an eigenvalue \(\alpha \in \overline{\mathbb{Q}}^\times\) of \(\mathrm{Frob}_{q_E}\) on \(T_\ell(J_E)\) (an \(\ell\)-adic unit since \(\ell \neq p\)). Let \(L_0 := \mathbb{Q}_\ell(\alpha)\) be the finite extension of \(\mathbb{Q}_\ell\) generated by \(\alpha\), with valuation ring \(\mathcal{O}_{L_0}\), maximal ideal \(\mathfrak{m}_{L_0}\), and finite residue field \(\mathbb{F}_{L_0}\). Choose a positive integer \(N\) divisible by both \(e_\ell\) and \(|\mathbb{F}_{L_0}^\times|\) (so that both \(\alpha^N\) and \(q_E^N\) lie in the profinite pro-\(\ell\) principal-unit group \(1 + \mathfrak{m}_{L_0}\)). Because \(1 + \mathfrak{m}_{L_0}\) is pro-\(\ell\), it kills the prime-to-\(\ell\) components of the profinite exponent \(u \in (\hat{\mathbb{Z}}^{(p')})^\times\), giving \(\lambda^N = (\alpha^N)^{u_\ell e_\ell} \in 1 + \mathfrak{m}_{L_0}\). Suppose for contradiction that \(\lambda^d = c_0(E, \gamma_E)^{\pm d}\) for some integer \(d \ge 1\). Raising to the \(N\)-th power yields
\[(\alpha^N)^{u_\ell e_\ell d} = \lambda^{N d} = c_0(E, \gamma_E)^{\pm N d} = (q_E^N)^{\mp u_\ell e_\ell d}.\]
Because both \(\alpha^N\) and \(q_E^N\) lie in \(1 + \mathfrak{m}_{L_0}\), taking the \(\ell\)-adic logarithm on \(1 + \mathfrak{m}_{L_0}\) gives
\[u_\ell e_\ell d \cdot \log_\ell\bigl(\alpha^N q_E^{\pm N}\bigr) = 0.\]
Since \(u_\ell \in \mathbb{Z}_\ell^\times\) and \(e_\ell d \neq 0\), we obtain \(\log_\ell(\alpha^N q_E^{\pm N}) = 0\), so \(\alpha q_E^{\pm 1}\) is a root of unity. This contradicts the Weil conjectures for curves over finite fields \cite{Weil1948}; \cite[\S{}19, Theorem 19.1]{Milne1986a}, according to which \(|\alpha|_{\mathbb{C}} = q_E^{1/2}\) and therefore \(|\alpha q_E^{\pm 1}|_{\mathbb{C}} = q_E^{1/2 \pm 1} \neq 1\).

In particular, setting \(d = 1\), \(\gamma_E^{e_\ell} - c_0(E, \gamma_E)\) has nonzero determinant on the free \(\mathbb{Z}_\ell\)-module \((J_{E, \ell}^{(p')})^\vee\) (as the dual operator of \(\gamma_E^{e_\ell} - c_0\) on \(J_{E,\ell}^{(p')}\) is \(\gamma_E^{-e_\ell} - c_0\), whose eigenvalues are \(\lambda^{-1} - c_0 \neq 0\) since \(\lambda \neq c_0^{-1}\)). Hence the dual endomorphism on \((J_{E, \ell}^{(p')})^\vee\) is injective with finite cokernel; by Pontryagin duality, \(\gamma_E^{e_\ell} - c_0(E, \gamma_E)\) acts on \(J_{E, \ell}^{(p')}\) surjectively with finite kernel.

(2) Write \(\overline{k} := \overline{\mathbb{F}}_{q_E}\) and decompose the divisor group over \(|X_E|\):
\[\mathrm{Div}(X_{E, \overline{k}}) \otimes_{\mathbb{Z}} (\mathbb{Q}_\ell / \mathbb{Z}_\ell)(-1) = \bigoplus_{v \in |X_E|} \bigoplus_{w \mid v} (\mathbb{Q}_\ell / \mathbb{Z}_\ell)(-1) \cdot [w].\]
Taking \(\widehat{\Gamma}_{E, p}\)-invariants (which commutes with direct sums) gives an embedding of \(\Gamma_E\)-modules
\[Q_{E, \ell}^{(p')} = \ker\Bigl(\deg : \bigoplus_{v \in |X_E|} D_v \longrightarrow (\mathbb{Q}_\ell / \mathbb{Z}_\ell)(-1)^{\widehat{\Gamma}_{E, p}}\Bigr) \hookrightarrow \bigoplus_{v \in |X_E|} D_v,\]
where \(D_v := \bigl(\bigoplus_{w \mid v} (\mathbb{Q}_\ell / \mathbb{Z}_\ell)(-1) \cdot [w]\bigr)^{\widehat{\Gamma}_{E, p}}\).

For each place \(v \in |X_E|\), factor its degree as \(\deg_E(v) = d_v^{(p')} \cdot p^{a_v}\) with \(p \nmid d_v^{(p')}\) and \(a_v \ge 0\). The \(d_v^{(p')} p^{a_v}\) geometric points \(w \mid v\) split into \(d_v^{(p')}\) orbits of size \(p^{a_v}\) under \(\widehat{\Gamma}_{E, p}\), and these \(d_v^{(p')}\) orbits are permuted transitively by \(\Gamma_E\). Consequently, \(\gamma_E^{d_v^{(p')}}\) fixes each \(\widehat{\Gamma}_{E, p}\)-orbit above \(v\), and hence \(\gamma_E^{e_\ell d_v^{(p')}}\) acts on \(D_v\) as multiplication by the scalar \(\chi_\ell(\gamma_E^{e_\ell d_v^{(p')}})^{-1} = c_0(E, \gamma_E)^{d_v^{(p')}}\).

First, let \(c = c_0(E, \gamma_E)\). Fix a topological generator \(\tau\) of \(\widehat{\Gamma}_{E, p} \cong \mathbb{Z}_p\) and set \(\beta := \chi_\ell(\tau)^{-1} \in \mathbb{Z}_\ell^\times\). Because \(\chi_\ell(\widehat{\Gamma}_{E, p})\) is a finite \(p\)-subgroup of \(\mathbb{Z}_\ell^\times\) (as \(1 + \ell\mathbb{Z}_\ell\) is pro-\(\ell\), and \(p \neq \ell\)), the order of \(\beta\) is some fixed \(p\)-power \(p^s\) (\(s \ge 0\); note that \(s \ge 1\) forces \(\ell\) odd and \(\beta \not\equiv 1 \pmod{\ell}\), so \(\beta - 1 \in \mathbb{Z}_\ell^\times\)). For every integer \(a \ge s\) and every place \(v \in |X_E|\) of degree \(\deg_E(v) = p^a\) (hence \(d_v^{(p')} = 1\)), choose a geometric point \(w_0 \mid v\) and label its \(\widehat{\Gamma}_{E, p}\)-orbit as \(w_i := \tau^i w_0\) (\(0 \le i \le p^a - 1\), with \(\tau^{p^a} w_0 = w_0\)). Under the twisted action \(\tau \cdot (x [w_i]) = (\beta x)[w_{i+1}]\), define the \textbf{twisted orbit sum} homomorphism
\[j_v : \mathbb{Q}_\ell / \mathbb{Z}_\ell \hookrightarrow \bigoplus_{w \mid v} (\mathbb{Q}_\ell / \mathbb{Z}_\ell)(-1) \cdot [w], \qquad j_v(x) := \sum_{i = 0}^{p^a - 1} \beta^i x [w_i].\]
Because \(\beta^{p^a} = 1\) (as \(a \ge s\)), we have \(\tau \cdot j_v(x) = \sum_{i=0}^{p^a - 1} \beta^{i+1} x [w_{i+1}] = j_v(x)\), so \(j_v\) is an injective map onto \(D_v \cong \mathbb{Q}_\ell / \mathbb{Z}_\ell\); moreover, since \(d_v^{(p')} = 1\), \(\gamma_E \in \Gamma_E\) fixes every point \(w_i \mid v\), so \(\gamma_E^{e_\ell}\) acts on \(j_v(\mathbb{Q}_\ell / \mathbb{Z}_\ell)\) by the scalar \(c_0(E, \gamma_E)\). Its degree is \(\deg j_v(x) = (\sum_{i=0}^{p^a - 1} \beta^i) x\):

\begin{itemize}
\item
  if \(s \ge 1\), then \(\beta - 1 \in \mathbb{Z}_\ell^\times\) and \((\beta - 1)\sum_{i=0}^{p^a - 1} \beta^i = \beta^{p^a} - 1 = 0\), so \(\deg j_v(x) = 0\) automatically and \(j_v(\mathbb{Q}_\ell/\mathbb{Z}_\ell) \subset Q_{E,\ell}^{(p')}\) directly;
\item
  if \(s = 0\) (\(\beta = 1\)), then \(\deg j_v(x) = p^a x\), so fixing one such place \(v_0\) of degree \(p^{a_{v_0}}\) and forming \(p^{a_{v_0}} j_v(x) - p^{a_v} j_{v_0}(x)\) (noting \(p \in \mathbb{Z}_\ell^\times\)) produces independent degree-\(0\) copies of \(\mathbb{Q}_\ell / \mathbb{Z}_\ell\) in \(Q_{E,\ell}^{(p')}\).
\end{itemize}

By the Weil bound for \(X_E(\mathbb{F}_{q_E^{p^a}})\), the number of closed points \(v \in |X_E|\) of degree \(p^a\) tends to \(+\infty\) as \(a \to \infty\), yielding infinitely many places \(v \in |X_E|\) of degree \(p^a\) (\(a \ge s\)) and hence an infinite direct sum \(\bigoplus^\infty (\mathbb{Q}_\ell / \mathbb{Z}_\ell)\) inside \(K_1 := \ker(\gamma_E^{e_\ell} - c_0(E, \gamma_E) \mid Q_{E, \ell}^{(p')})\).

Put \(B_1 := \ker(\gamma_E^{e_\ell} - c_0(E, \gamma_E) \mid M_{E, \ell}^\vee)\) and \(A_1 := \ker(\gamma_E^{e_\ell} - c_0(E, \gamma_E) \mid J_{E, \ell}^{(p')})\). By (1), \(\gamma_E^{e_\ell} - c_0(E, \gamma_E)\) is surjective on \(J_{E, \ell}^{(p')}\) with finite kernel \(A_1\) (say \(\ell^r A_1 = 0\)), so the snake lemma applied to Proposition 4.1 gives a short exact sequence
\[0 \longrightarrow A_1 \longrightarrow B_1 \longrightarrow K_1 \longrightarrow 0.\]
We verify directly that \((B_1)_{\mathrm{div}}\) surjects onto \((K_1)_{\mathrm{div}}\): given any \(z_0 \in (K_1)_{\mathrm{div}}\), choose a sequence \(z_0, z_1, z_2, \dots \in (K_1)_{\mathrm{div}}\) with \(\ell z_{k+1} = z_k\) for all \(k \ge 0\), and lift each \(z_k\) to an element \(b_k \in B_1\). Since \(\ell b_{k+1} - b_k \in A_1\) and \(\ell^r A_1 = 0\), the elements \(w_k := \ell^r b_{k + r} \in B_1\) satisfy \(\ell w_{k+1} = \ell^r (\ell b_{k + r + 1}) = \ell^r b_{k + r} = w_k\) for all \(k \ge 0\); thus \(w_0 \in (B_1)_{\mathrm{div}}\) maps to \(\ell^r z_r = z_0\). Hence \(\operatorname{corank}_{\mathbb{Z}_\ell}((B_1)_{\mathrm{div}}) \ge \operatorname{corank}_{\mathbb{Z}_\ell}((K_1)_{\mathrm{div}}) = \infty\).

Conversely, let \(c \in U_\ell\) with \(c \neq c_0(E, \gamma_E)\). We claim that \(\ker(\gamma_E^{e_\ell} - c \mid Q_{E, \ell}^{(p')})_{\mathrm{div}} = 0\). Suppose \(x \in \ker(\gamma_E^{e_\ell} - c \mid Q_{E, \ell}^{(p')})_{\mathrm{div}}\), and write \(x = (x_v)_{v \in |X_E|} \in \bigoplus_v D_v\). For any \(r \ge 1\), there exists \(y^{(r)} \in \ker(\gamma_E^{e_\ell} - c \mid Q_{E, \ell}^{(p')})\) with \(\ell^r y^{(r)} = x\). Since each summand \(D_v\) is \(\Gamma_E\)-stable, the \(v\)-coordinate \(y^{(r)}_v \in D_v\) satisfies both \(\gamma_E^{e_\ell} y^{(r)}_v = c y^{(r)}_v\) and \(\gamma_E^{e_\ell d_v^{(p')}} y^{(r)}_v = c_0(E, \gamma_E)^{d_v^{(p')}} y^{(r)}_v\). Therefore
\[\bigl(c^{d_v^{(p')}} - c_0(E, \gamma_E)^{d_v^{(p')}}\bigr) \, y^{(r)}_v = 0.\]
Because \(U_\ell\) is torsion-free and \(c \neq c_0(E, \gamma_E)\), we have \(c^{d_v^{(p')}} \neq c_0(E, \gamma_E)^{d_v^{(p')}}\), so \(k_v := v_\ell\bigl(c^{d_v^{(p')}} - c_0(E, \gamma_E)^{d_v^{(p')}}\bigr) < \infty\) is a finite integer independent of \(r\). Choosing \(r > k_v\) yields \(x_v = \ell^r y^{(r)}_v = 0\). As this holds for every \(v \in |X_E|\), we have \(x = 0\). Thus \(\ker(\gamma_E^{e_\ell} - c \mid Q_{E, \ell}^{(p')})_{\mathrm{div}} = 0\). From the exact sequence \(0 \to J_{E, \ell}^{(p')} \to M_{E, \ell}^\vee \to Q_{E, \ell}^{(p')} \to 0\), it follows that \(\ker(\gamma_E^{e_\ell} - c \mid M_{E, \ell}^\vee)_{\mathrm{div}} \subset J_{E, \ell}^{(p')}\), which has finite \(\mathbb{Z}_\ell\)-corank at most \(2 g_E\).
\end{proof}

We now recover the exact subgroup \(J_{E, \ell}^{(p')} \subset M_{E, \ell}^\vee\) \emph{integrally} and purely group-theoretically via a weight-\(1\) (cyclotomic-avoiding) characterization.

\begin{rmk}{Definition 4.3}[{Weight-\(1\) Submodules}]
\emph{Let \(\gamma_E\) be a topological generator of \(\Gamma_E\) and let \(c_0 := c_0(E, \gamma_E) \in U_\ell\) be the unique cyclotomic scalar characterized by Proposition 4.2(2). We call a \(\Gamma_E\)-stable, \(\ell\)-divisible, cofinitely generated subgroup \(S \subset M_{E, \ell}^\vee\) a \textbf{weight-\(1\) submodule} if no eigenvalue \(\lambda \in \overline{\mathbb{Q}}_\ell^\times\) of \(\gamma_E^{e_\ell}\) on \(S^\vee \otimes_{\mathbb{Z}_\ell} \overline{\mathbb{Q}}_\ell\) satisfies \(\lambda^d = c_0^{\pm d}\) for any integer \(d \ge 1\).}
\end{rmk}

Note that because \(\Gamma_E^{e_\ell}\) and the character \(\chi_\ell|_{\Gamma_E^{e_\ell}}\) depend only on \(\Gamma_E\) (and not on the choice of topological generator \(\gamma_E\)), the notion of a weight-\(1\) submodule depends purely on the pair \((M_{E, \ell}^\vee, \Gamma_E)\).

\begin{stmt}{Proposition 4.4}[{Integral Group-Theoretic Recovery of \(J_{E, \ell}^{(p')}\)}]
\textit{The subgroup \(J_{E, \ell}^{(p')} \subset M_{E, \ell}^\vee\) is the unique largest weight-\(1\) submodule of \(M_{E, \ell}^\vee\): it is itself a weight-\(1\) submodule, and every weight-\(1\) submodule \(S \subset M_{E, \ell}^\vee\) is contained in \(J_{E, \ell}^{(p')}\). Equivalently, on the Pontryagin dual side, \((J_{E, \ell}^{(p')})^\vee = M_{E, \ell} / R_{E, \ell}\), where \(R_{E, \ell}\) is the intersection of the kernels of all continuous \(\Gamma_E\)-equivariant homomorphisms \(f : M_{E, \ell} \to N\) into finitely generated free \(\mathbb{Z}_\ell\)-modules \(N\) on which no eigenvalue \(\lambda\) of \(\gamma_E^{e_\ell}\) satisfies \(\lambda^d = c_0^{\pm d}\) for any \(d \ge 1\).}
\end{stmt}

\begin{proof}[Proof]
By Proposition 4.2(1) and its proof, \(J_{E, \ell}^{(p')}\) is \(\Gamma_E\)-stable, \(\ell\)-divisible, cofinitely generated, and satisfies the eigenvalue exclusion \(\lambda^d \neq c_0^{\pm d}\) for all \(d \ge 1\); hence \(J_{E, \ell}^{(p')}\) is a weight-\(1\) submodule of \(M_{E, \ell}^\vee\).

Conversely, let \(S \subset M_{E, \ell}^\vee\) be any weight-\(1\) submodule, and let \(S' \subset Q_{E, \ell}^{(p')}\) be the image of \(S\) under the canonical projection \(M_{E, \ell}^\vee \twoheadrightarrow Q_{E, \ell}^{(p')}\) of Proposition 4.1. As a \(\Gamma_E\)-equivariant quotient of \(S\), the subgroup \(S'\) is \(\Gamma_E\)-stable, \(\ell\)-divisible, and cofinitely generated, so its Pontryagin dual \(N := (S')^\vee\) is a finitely generated free \(\mathbb{Z}_\ell\)-module, and the surjection \(S \twoheadrightarrow S'\) dualizes to an injective \(\Gamma_E\)-equivariant homomorphism \(N \hookrightarrow S^\vee\). In particular, every eigenvalue \(\lambda\) of \(\gamma_E^{e_\ell}\) on \(N \otimes_{\mathbb{Z}_\ell} \overline{\mathbb{Q}}_\ell\) is also an eigenvalue on \(S^\vee \otimes_{\mathbb{Z}_\ell} \overline{\mathbb{Q}}_\ell\), and therefore satisfies \(\lambda^d \neq c_0^{\pm d}\) for every \(d \ge 1\).

On the other hand, the \(\Gamma_E\)-equivariant inclusion \(S' \hookrightarrow Q_{E, \ell}^{(p')} \hookrightarrow \bigoplus_{v \in |X_E|} D_v\) dualizes to a continuous \(\Gamma_E\)-equivariant surjection of profinite \(\mathbb{Z}_\ell\)-modules
\[\pi : \prod_{v \in |X_E|} D_v^\vee \twoheadrightarrow N.\]
Consider the reduction modulo \(\ell\), \(\bar{\pi} : \prod_{v \in |X_E|} D_v^\vee \twoheadrightarrow N / \ell N\). Because \(N / \ell N\) is finite (discrete) and \(\bar{\pi}\) is continuous, \(\ker(\bar{\pi})\) is an open subgroup of the profinite product \(\prod_{v \in |X_E|} D_v^\vee\). By the definition of the product topology, there exists a \emph{finite} subset \(\Sigma \subset |X_E|\) such that \(\prod_{v \notin \Sigma} D_v^\vee \subset \ker(\bar{\pi})\). Consequently, the image \(\pi\bigl(\prod_{v \in \Sigma} D_v^\vee\bigr) \subset N\) maps surjectively onto \(N / \ell N\). Because \(N\) is a finitely generated \(\mathbb{Z}_\ell\)-module, Nakayama's lemma implies
\[\pi\left(\prod_{v \in \Sigma} D_v^\vee\right) = N.\]

Set \(d := \operatorname{lcm}_{v \in \Sigma} d_v^{(p')} \ge 1\) (taking \(d = 1\) if \(\Sigma = \emptyset\)). As shown in the proof of Proposition 4.2(2), on each \(D_v\) (\(v \in \Sigma\)) the operator \(\gamma_E^{e_\ell d}\) acts as multiplication by the scalar \(c_0^d\). Under the contragredient action \((\gamma \cdot \psi)(x) = \psi(\gamma^{-1} x)\) on \(D_v^\vee\), the operator \(\gamma_E^{e_\ell d}\) therefore acts on \(\prod_{v \in \Sigma} D_v^\vee\) as multiplication by the scalar \(c_0^{-d}\). Because \(\pi : \prod_{v \in \Sigma} D_v^\vee \twoheadrightarrow N\) is \(\Gamma_E\)-equivariant and surjective, \(\gamma_E^{e_\ell d}\) acts on all of \(N\) as multiplication by \(c_0^{-d}\). If \(N \neq 0\), then every eigenvalue \(\lambda\) of \(\gamma_E^{e_\ell}\) on \(N \otimes_{\mathbb{Z}_\ell} \overline{\mathbb{Q}}_\ell\) satisfies \(\lambda^d = c_0^{-d}\), contradicting the fact that \(S\) is weight-\(1\). Hence \(N = 0\), so \(S' = 0\), which means \(S \subset \ker(M_{E, \ell}^\vee \to Q_{E, \ell}^{(p')}) = J_{E, \ell}^{(p')}\).

The dual characterization follows by Pontryagin duality: a \(\Gamma_E\)-stable, \(\ell\)-divisible, cofinitely generated subgroup \(S \subset M_{E, \ell}^\vee\) corresponds bijectively to a continuous \(\Gamma_E\)-equivariant surjection \(M_{E, \ell} \twoheadrightarrow S^\vee\) onto a finitely generated free \(\mathbb{Z}_\ell\)-module, and maximality of \(J_{E, \ell}^{(p')}\) identifies \(\ker(M_{E, \ell} \twoheadrightarrow (J_{E, \ell}^{(p')})^\vee)\) with the intersection \(R_{E, \ell}\) of the kernels of all continuous \(\Gamma_E\)-equivariant homomorphisms \(f : M_{E, \ell} \to N\) into weight-\(1\) finitely generated free \(\mathbb{Z}_\ell\)-modules \(N\).
\end{proof}

The following proposition is the key bridge from Stage II to Stage III: it extracts exact prime-to-\(p\) class numbers \(|J_E(\mathbb{F}_{q_E^n})|^{(p')}\) and the invariant \(q_E^{g_E}\) \emph{before} the \(p\)-part of the constant-field extension is known.

\begin{stmt}{Proposition 4.5}[{Exact Prime-to-\(p\) Class Numbers and Recovery of \(q_E^{g_E}\)}]
\textit{For every finite abelian extension \(E/K\), every prime \(\ell \neq p\), and every integer \(n \ge 1\) coprime to \(p\), the \(\Gamma_E^n\)-invariant subgroup \((J_{E, \ell}^{(p')})^{\Gamma_E^n}\) is finite of exact order}
\[\Bigl|\bigl(J_{E, \ell}^{(p')}\bigr)^{\Gamma_E^n}\Bigr| = \bigl|J_E(\mathbb{F}_{q_E^n})(\ell)\bigr|.\]
\textit{Consequently, the product}
\[N_E(n) := \prod_{\ell \neq p} \Bigl|\bigl(J_{E, \ell}^{(p')}\bigr)^{\Gamma_E^n}\Bigr| = \bigl|J_E(\mathbb{F}_{q_E^n})\bigr|^{(p')}\]
\textit{equals the exact prime-to-\(p\) part of \(|J_E(\mathbb{F}_{q_E^n})|\) (with all but finitely many factors equal to \(1\)), and the limit over rational primes \(n \to \infty\) exists and equals}
\[A(E) := \lim_{\substack{n \to \infty \\ n \text{ prime}}} N_E(n)^{1/n} = q_E^{g_E}.\]
\end{stmt}

\begin{proof}[Proof]
Because \(\widehat{\Gamma}_E = \widehat{\Gamma}_{E, p} \times \Gamma_E \cong \mathbb{Z}_p \times \hat{\mathbb{Z}}^{(p')}\) and \(p \nmid n\), the closed subgroup generated by \(\mathrm{Frob}_{q_E}^n\) inside \(\widehat{\Gamma}_E\) is
\[\overline{\langle \mathrm{Frob}_{q_E}^n \rangle} = n \widehat{\Gamma}_E = \widehat{\Gamma}_{E, p} \times \Gamma_E^n.\]
Therefore,
\[\begin{aligned} \bigl(J_{E, \ell}^{(p')}\bigr)^{\Gamma_E^n} &= \Bigl(\bigl(J_E(\overline{\mathbb{F}}_{q_E})[\ell^\infty](-1)\bigr)^{\widehat{\Gamma}_{E, p}}\Bigr)^{\Gamma_E^n} = \bigl(J_E(\overline{\mathbb{F}}_{q_E})[\ell^\infty](-1)\bigr)^{\overline{\langle \mathrm{Frob}_{q_E}^n \rangle}} \\ &= \ker\bigl(\mathrm{Frob}_{q_E}^n - q_E^n \;\big|\; J_E(\overline{\mathbb{F}}_{q_E})[\ell^\infty]\bigr). \end{aligned}\]
By Proposition 4.1, the Pontryagin dual of \(J_E(\overline{\mathbb{F}}_{q_E})[\ell^\infty](-1)\) is canonically \(\widehat{\Gamma}_E\)-equivariantly isomorphic to \(T_\ell(J_E)\). Taking Pontryagin duals converts \(\mathrm{Frob}_{q_E}^n\)-invariants into \(\mathrm{Frob}_{q_E}^n\)-coinvariants:
\[\Bigl(\bigl(J_{E, \ell}^{(p')}\bigr)^{\Gamma_E^n}\Bigr)^\vee \cong T_\ell(J_E) / (\mathrm{Frob}_{q_E}^n - 1) T_\ell(J_E).\]
Since \(\det(\mathrm{Frob}_{q_E}^n - 1 \mid T_\ell(J_E)) = \prod_{i=1}^{2g_E}(\alpha_i^n - 1) = |J_E(\mathbb{F}_{q_E^n})| \in \mathbb{Z}_{>0}\), the coinvariant group \(T_\ell(J_E) / (\mathrm{Frob}_{q_E}^n - 1) T_\ell(J_E)\) is finite of order \(|\det(\mathrm{Frob}_{q_E}^n - 1 \mid T_\ell(J_E))|_\ell^{-1} = |J_E(\mathbb{F}_{q_E^n})(\ell)|\) (matching the order of \(\ker(\mathrm{Frob}_{q_E}^n - q_E^n \mid J_E[\ell^\infty])\) via the eigenvalue pairing \(\alpha_i \leftrightarrow q_E / \alpha_i\)). Hence \(|(J_{E, \ell}^{(p')})^{\Gamma_E^n}| = |J_E(\mathbb{F}_{q_E^n})(\ell)|\), and multiplying over all primes \(\ell \neq p\) gives \(N_E(n) = |J_E(\mathbb{F}_{q_E^n})|^{(p')}\).

To evaluate the limit \(A(E)\), fix an algebraic closure \(\overline{\mathbb{Q}}_p\) of \(\mathbb{Q}_p\) with normalized valuation \(v_p\) (\(v_p(p) = 1\)), and let \(F / \mathbb{Q}_p\) be the finite extension generated by the eigenvalues \(\alpha_1, \dots, \alpha_{2g_E}\) of \(\mathrm{Frob}_{q_E}\) on \(T_\ell(J_E)\), with valuation ring \(\mathcal{O}_F\), maximal ideal \(\mathfrak{p}_F\), and finite residue field \(\mathbb{F}_{p^d}\). Let \(n \ge 1\) be any integer coprime to \(p(p^d - 1)\) (in particular, any rational prime \(n > \max(p, p^d - 1)\)). For each \(i = 1, \dots, 2g_E\), since \(\alpha_i\) is an algebraic integer:

\begin{itemize}
\item
  If \(v_p(\alpha_i) > 0\), then \(v_p(\alpha_i^n - 1) = 0\).
\item
  If \(v_p(\alpha_i) = 0\) and \(\alpha_i \not\equiv 1 \pmod{\mathfrak{p}_F}\), then the order of \(\alpha_i \bmod \mathfrak{p}_F\) in \(\mathbb{F}_{p^d}^\times\) is a divisor of \(p^d - 1\) greater than \(1\); since \(\gcd(n, p^d - 1) = 1\), we still have \(\alpha_i^n \not\equiv 1 \pmod{\mathfrak{p}_F}\), so \(v_p(\alpha_i^n - 1) = 0\).
\item
  If \(v_p(\alpha_i) = 0\) and \(\alpha_i \equiv 1 \pmod{\mathfrak{p}_F}\), write \(\alpha_i = 1 + \pi\) with \(v_p(\pi) > 0\). Expanding \(\alpha_i^n - 1 = n \pi + \sum_{k=2}^n \binom{n}{k} \pi^k\), we observe that \(v_p(n\pi) = v_p(\pi)\) (since \(p \nmid n\)) whereas \(v_p(\binom{n}{k} \pi^k) \ge k v_p(\pi) > v_p(\pi)\) for all \(k \ge 2\); by the strict ultrametric inequality, \(v_p(\alpha_i^n - 1) = v_p(\pi) = v_p(\alpha_i - 1)\), independent of \(n\).
\end{itemize}

Summing over \(i = 1, \dots, 2g_E\), we conclude that the \(p\)-part \(|J_E(\mathbb{F}_{q_E^n})(p)| = C_E\) is a fixed positive constant independent of \(n\) for all primes \(n > \max(p, p^d - 1)\). By the Weil bound \cite{Weil1948},
\[(q_E^{n/2} - 1)^{2g_E} \le |J_E(\mathbb{F}_{q_E^n})| = C_E \cdot N_E(n) \le (q_E^{n/2} + 1)^{2g_E},\]
and taking \(n\)-th roots and letting the prime \(n \to \infty\) gives \(\lim_{n \to \infty,\, n \text{ prime}} N_E(n)^{1/n} = q_E^{g_E}\).
\end{proof}

\section{\texorpdfstring{Stage III: The Full Constant-Field Extension, \(q\), Full Tate Modules, and Exact Arithmetic Frobenius}{Stage III: The Full Constant-Field Extension, q, Full Tate Modules, and Exact Arithmetic Frobenius}}

In this section we isolate the unique constant-field \(\mathbb{Z}_p\)-extension \(K\overline{\mathbb{F}}_{q_K}^{(p)} / K\) inside \(G_K^2\), recover the exact constant-field size \(q_K\) and all full \(\ell\)-adic Tate modules \(T_\ell(J_E)\), and pin down the exact arithmetic Frobenius generator \(\mathrm{Frob}_{q_K} \in \widehat{\Gamma}_K\).

\begin{stmt}{Lemma 5.1}[{Genus Growth in Geometric \(\mathbb{Z}_p\)-Towers}]
\textit{Let \(F_0\) be a global function field of characteristic \(p\), and let \(F_0 \subset F_1 \subset F_2 \subset \cdots\) be a geometric \(\mathbb{Z}_p\)-tower (that is, \(\bigcup_{k \ge 0} F_k\) is a Galois extension of \(F_0\) with Galois group \(\mathbb{Z}_p\), \([F_k : F_0] = p^k\), and every \(F_k\) has the same exact constant field as \(F_0\)). Then}
\[\lim_{k \to \infty} \frac{g_{F_k}}{p^k} = +\infty.\]
\end{stmt}

\begin{proof}[Proof]
(Compare \cite{GoldKisilevsky1988} and \cite[Corollary 4.2 and Remark 4.3]{KostersWan2018} for finer genus asymptotics and corrections in geometric \(\mathbb{Z}_p\)-towers; we give a short self-contained lower bound.) Let \(F_\infty := \bigcup_{k \ge 0} F_k\). By global class field theory, every unramified geometric abelian extension of \(F_0\) has degree at most \(|\mathrm{Pic}^0(X_{F_0})| < \infty\). Since \(\operatorname{Gal}(F_\infty / F_0) \cong \mathbb{Z}_p\) is infinite, at least one place \(v_0 \in |X_{F_0}|\) must ramify in \(F_\infty / F_0\). Because every closed nontrivial subgroup of \(\mathbb{Z}_p\) is open, the inertia subgroup of \(v_0\) in \(\operatorname{Gal}(F_\infty / F_0)\) has finite index \(p^{k_0}\) for some \(k_0 \ge 0\). Fix a place \(v\) of \(F_{k_0}\) lying over \(v_0\); then \(v\) is totally ramified in the \(\mathbb{Z}_p\)-tower \(F_{k_0 + k} / F_{k_0}\) for all \(k \ge 1\).

For each \(k \ge 0\), let \(w_k\) be the unique place of \(F_{k_0 + k}\) above \(v\) and set \(M_k := (F_{k_0 + k})_{w_k}\), so that \(M_0 = (F_{k_0})_v\) and the union \(M_\infty := \bigcup_{k \ge 0} M_k\) is a totally ramified algebraic local \(\mathbb{Z}_p\)-extension of \(M_0\) with Galois group \(G = \operatorname{Gal}(M_\infty / M_0) \cong \mathbb{Z}_p\). Let \(\{G^u\}_{u \ge -1}\) be the upper ramification filtration on \(G\) \cite[Chapter IV, \S{}3]{Serre1979}. Because \(G \cong \mathbb{Z}_p\) is pro-\(p\), its tame inertia quotient \(G^0 / G^{0+}\) (whose order is prime to \(p\)) is trivial, so \(0\) is not a jump and every jump \(u\) where \(G^u \neq G^{u+}\) satisfies \(u > 0\). By the Hasse--Arf theorem \cite[Chapter V, \S{}7, Theorem 1]{Serre1979}, every such jump \(u > 0\) is a positive integer. Moreover, for every integer \(u \ge 1\), the graded quotient \(G^u / G^{u+}\) embeds into the additive group of the residue field of \(M_0\) \cite[Chapter IV, \S{}2, Proposition 7 and Corollary 3]{Serre1979} and is therefore an elementary abelian \(p\)-group (of exponent \(p\)). Since \(G \cong \mathbb{Z}_p\) is pro-cyclic, every elementary abelian \(p\)-quotient of a closed subgroup of \(G\) has order at most \(p\); hence \(|G^u / G^{u+}| = p\) at every jump \(u\).

Let \(1 \le u_1 < u_2 < \cdots\) denote the strictly increasing sequence of upper ramification jumps of \(G\), so that \(G^{u_n} = p^{n-1}\mathbb{Z}_p\) and \(G^{u_n +} = p^n \mathbb{Z}_p\) for every \(n \ge 1\). Because the \(u_n\) are strictly increasing positive integers, we have \(u_n \ge n\) for all \(n \ge 1\). For any integer \(k \ge 1\), every character \(\chi\) of \(\operatorname{Gal}(M_k / M_0) \cong \mathbb{Z} / p^k \mathbb{Z}\) of exact order \(p^n\) (\(1 \le n \le k\)) has Artin conductor exponent \(f(\chi) = u_n + 1 \ge n + 1\) \cite[Chapter VI, \S{}2--\S{}3]{Serre1979}. By the conductor--discriminant formula \cite[Chapter VI, \S{}3]{Serre1979}, the valuation of the discriminant of \(M_k / M_0\) at \(v\) satisfies
\[v(\mathfrak{d}_{M_k / M_0}) = \sum_{\chi \in \widehat{\mathbb{Z}/p^k\mathbb{Z}}} f(\chi) = \sum_{n=1}^k \phi(p^n)(u_n + 1) \ge \sum_{n=1}^k p^{n-1}(p-1)(n + 1) \ge (p - 1) k p^{k-1}.\]
By the Riemann--Hurwitz formula applied to the geometric degree-\(p^k\) cover \(X_{F_{k_0 + k}} \to X_{F_{k_0}}\), the contribution of the single place \(v\) (with \(\deg_{F_{k_0}}(v) \ge 1\)) already gives
\[2 g_{F_{k_0 + k}} - 2 \ge p^k (2 g_{F_{k_0}} - 2) + \deg_{F_{k_0}}(v) \cdot v(\mathfrak{d}_{M_k / M_0}) \ge p^k (2 g_{F_{k_0}} - 2) + (p - 1) k p^{k-1}.\]
Dividing by \(2 p^{k_0 + k}\) gives
\[\frac{g_{F_{k_0 + k}}}{p^{k_0 + k}} \ge \frac{g_{F_{k_0}} - 1}{p^{k_0}} + \frac{p - 1}{2 p^{k_0 + 1}} \, k \longrightarrow +\infty \qquad (k \to \infty). \qedhere\]
\end{proof}

Before stating Theorem 5.3, we establish a general class-field-theoretic construction of geometric abelian covers of prescribed genus properties (serving both Theorem 5.3(1), (3) and Theorem 5.4).

\begin{stmt}{Lemma 5.2}[{Existence of Geometric Cyclic Covers with Prescribed Genus Properties}]
\textit{Let \(K\) be a global function field of characteristic \(p\) with exact constant field \(\mathbb{F}_q\).}

\begin{enumerate}
\item
  \textit{There exists a finite geometric cyclic extension \(E/K\) (i.e., \(E \subset K^{\mathrm{ab}}\) with \(\mathbb{F}_{q_E} = \mathbb{F}_q\)) such that \(p \nmid g_E\) (and in particular \(g_E \ge 1\)).}
\item
  \textit{For any finite abelian extension \(E/K\) inside \(K^{\mathrm{ab}}\), there exists a finite abelian extension \(F/K\) inside \(K^{\mathrm{ab}}\) containing \(E\) such that \(F/E\) is purely geometric (\(\mathbb{F}_{q_F} = \mathbb{F}_{q_E}\)) and \(g_F \ge 1\).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) If \(p \nmid g_K\), we simply take \(E = K\) (note \(p \nmid g_K\) implies \(g_K \ge 1\)). Assume now that \(p \mid g_K\). Choose a prime \(r \neq p\) and an integer \(m \ge 1\) as follows:

\begin{itemize}
\item
  If \(p\) is odd, take \(r := 2\) and \(m := 1\) (since \(q\) is odd, \(r \mid (q^m - 1)\)).
\item
  If \(p = 2\) and \(q \ge 4\), then \(q - 1 \equiv 3 \pmod{4}\), so \(q - 1\) admits a prime divisor \(r \equiv 3 \pmod{4}\); take this \(r\) and \(m := 1\).
\item
  If \(p = 2\) and \(q = 2\), take \(r := 7 \equiv 3 \pmod{4}\) and \(m := 3\) (so \(r = q^m - 1\)).
\end{itemize}

In all three cases, \(r\) is a prime distinct from \(p\) dividing \(q^m - 1\). By the Weil bound for closed points of \(X_K\), every sufficiently large positive integer \(d\) occurs as the degree of a closed point of \(X_K\). We choose two distinct places \(v_1, v_2 \in |X_K|\) of degrees \(d_1 := \deg_K(v_1)\) and \(d_2 := \deg_K(v_2)\) such that \(m \mid d_1\), \(m \mid d_2\), and:

\begin{itemize}
\item
  if \(p\) is odd (\(r = 2\), \(m = 1\)), \(d_1\) and \(d_2\) are odd with \(d_1 + d_2 \equiv 4 \pmod{2p}\) (e.g., \(d_1 = 2p k_1 + 1\) and \(d_2 = 2p k_2 + 3\) for large \(k_1, k_2\));
\item
  if \(p = 2\) and \(q \ge 4\) (\(r \equiv 3 \pmod{4}\), \(m = 1\)), \(d_1\) is odd, \(d_2\) is even, and \(d_1 \equiv d_2 \equiv 1 \pmod{r}\) (compatible by the Chinese remainder theorem since \(r\) is odd: take \(d_1 = 2r k_1 + 1\) and \(d_2 = 2r k_2 + (r + 1)\) for large \(k_1, k_2\));
\item
  if \(p = 2\) and \(q = 2\) (\(r = 7\), \(m = 3\)), \(d_1 = 3(2k_1 + 1)\) is odd and \(d_2 = 6 k_2\) is even for large \(k_1, k_2\).
\end{itemize}

Because \(m \mid d_i\) and \(r \mid (q^m - 1)\), we have \(r \mid (q^{d_i} - 1) = |\mathbb{F}_{q_{v_i}}^\times|\) for \(i = 1, 2\). Under the canonical \(r\)-th power-residue maps \(\theta_i : \mathbb{F}_{q_{v_i}}^\times / (\mathbb{F}_{q_{v_i}}^\times)^r \xrightarrow{\sim} \mu_r(\mathbb{F}_{q_{v_i}})\) given by \(x \mapsto x^{(q^{d_i} - 1)/r}\), an element \(x \in \mathbb{F}_q^\times\) satisfies
\[x^{(q^{d_i} - 1)/r} = \bigl(x^{(q-1)/r}\bigr)^{(q^{d_i} - 1)/(q - 1)} = \bigl(x^{(q-1)/r}\bigr)^{d_i}\]
whenever \(r \mid (q - 1)\) (since \(q \equiv 1 \pmod{r}\) implies \((q^{d_i} - 1)/(q - 1) \equiv d_i \pmod{r}\)), while for \(q = 2\) we have \(\mathbb{F}_q^\times = \{1\}\). Choosing the same identification \(\mu_r(\mathbb{F}_q) \xrightarrow{\sim} \mathbb{Z}/r\mathbb{Z}\) at both places \(v_1\) and \(v_2\) whenever \(r \mid (q - 1)\) (where \(\mu_r(\mathbb{F}_{q_{v_i}}) = \mu_r(\mathbb{F}_q)\)), our choice of \(d_1, d_2\) ensures \(d_1 \equiv d_2 \pmod{r}\), so the image of \(\mathbb{F}_q^\times\) inside \((\mathbb{Z}/r\mathbb{Z})^2\) lies in the diagonal subgroup \(\{(a, a) : a \in \mathbb{Z}/r\mathbb{Z}\}\). Hence the homomorphism \((\mathbb{Z}/r\mathbb{Z})^2 \to \mathbb{Z}/r\mathbb{Z}\), \((a, b) \mapsto a - b\), vanishes on the image of \(\mathbb{F}_q^\times\) and is nontrivial on both factors. It therefore defines a continuous surjection \(\psi_0 : I_K = \operatorname{im}(\prod_v \mathcal{O}_v^\times \to C_K^0) \twoheadrightarrow \mathbb{Z}/r\mathbb{Z}\) that is nontrivial on \(\mathcal{O}_{v_1}^\times\) and \(\mathcal{O}_{v_2}^\times\) and trivial on \(\mathcal{O}_w^\times\) for all \(w \notin \{v_1, v_2\}\).

Since \(\mathbb{Q}/\mathbb{Z}\) is divisible (hence injective as an abelian group) and \(C_K^0 / I_K \cong \mathrm{Pic}^0(X_K)\) is finite, embedding \(\mathbb{Z}/r\mathbb{Z} = \frac{1}{r}\mathbb{Z}/\mathbb{Z} \subset \mathbb{Q}/\mathbb{Z}\) allows us to extend \(\psi_0\) to a continuous homomorphism \(\psi_1 : C_K^0 \to \mathbb{Q}/\mathbb{Z}\) with finite cyclic image; replacing \(\psi_1\) by its \(r\)-primary component (since \(\operatorname{im}(\psi_0) = \frac{1}{r}\mathbb{Z}/\mathbb{Z}\) is already \(r\)-primary) yields a continuous surjection \(\psi_1 : C_K^0 \twoheadrightarrow \frac{1}{r^s}\mathbb{Z}/\mathbb{Z} \cong \mathbb{Z}/r^s\mathbb{Z}\) for some integer \(s \ge 1\) whose restriction to \(I_K\) equals \(\psi_0\) (mapping onto the unique subgroup of order \(r\)). Extending \(\psi_1\) to \(C_K \cong C_K^0 \times \mathbb{Z}\) by sending a degree-\(1\) generator to \(0\) yields a continuous surjection \(\psi : G_K^{\mathrm{ab}} \twoheadrightarrow \mathbb{Z}/r^s\mathbb{Z}\) cutting out a cyclic extension \(E/K\) of degree \(r^s\). Because \(\psi|_{C_K^0} = \psi_1\) is surjective onto \(\mathbb{Z}/r^s\mathbb{Z} = \operatorname{Gal}(E/K)\), the Galois group \(\operatorname{Gal}(E \cdot K\overline{\mathbb{F}}_q / K\overline{\mathbb{F}}_q) = \psi(C_K^0)\) has full order \(r^s\), so \(E \cap K\overline{\mathbb{F}}_q = K\) and \(E/K\) is purely geometric.

By local--global compatibility of Artin reciprocity, \(E/K\) is unramified outside \(\{v_1, v_2\}\) and tamely ramified with ramification index \(e(w / v_i) = |\psi_0(\mathcal{O}_{v_i}^\times)| = r\) at every place \(w \mid v_i\) (\(i = 1, 2\)). Thus \(\sum_{w \mid v_i} f(w / v_i) = [E : K] / r = r^{s-1}\), so the Riemann--Hurwitz ramification contribution over \(v_i\) is \(\sum_{w \mid v_i} (e(w/v_i) - 1) f(w/v_i) d_i = r^{s-1}(r - 1) d_i\). By the Riemann--Hurwitz formula,
\[2 g_E - 2 = r^s (2 g_K - 2) + r^{s-1} (r - 1)(d_1 + d_2),\]
which simplifies to
\[g_E = r^s g_K - (r^s - 1) + r^{s-1} \frac{r - 1}{2} (d_1 + d_2).\]
We check \(g_E \bmod p\) in both cases (recalling \(p \mid g_K\)):

\begin{itemize}
\item
  If \(p\) is odd (\(r = 2\)), the formula reads \(g_E = 2^s g_K + 1 + 2^{s-2}(d_1 + d_2 - 4)\) (with \(2^{s-2}(d_1 + d_2 - 4) = (d_1 + d_2 - 4)/2\) when \(s = 1\)). Since \(2p \mid (d_1 + d_2 - 4)\) and \(p \mid g_K\), we obtain \(g_E \equiv 1 \pmod{p}\) for every \(s \ge 1\).
\item
  If \(p = 2\) (\(r \equiv 3 \pmod{4}\)), then \(r^s g_K\) and \(r^s - 1\) are even, whereas \(r^{s-1}\), \((r - 1)/2\), and \(d_1 + d_2\) are all odd; hence \(g_E \equiv 1 \pmod{2}\) for every \(s \ge 1\).
\end{itemize}

In both cases, \(p \nmid g_E\) (and hence \(g_E \ge 1\)).

(2) Let \(E/K\) be any finite abelian extension inside \(K^{\mathrm{ab}}\). If \(g_E \ge 1\), take \(F = E\). Assume \(g_E = 0\). Pick any prime \(r > \max(p, q, [E : K], |\mathrm{Pic}^0(X_K)|)\), and let \(m := \operatorname{ord}_{\mathbb{F}_r^\times}(q) \ge 1\), so \(r \mid (q^m - 1)\). Using the Weil bound, choose two distinct places \(v_1, v_2 \in |X_K|\) that are \emph{unramified} in \(E/K\) and have degrees \(d_1, d_2 \ge 3\) divisible by \(m\). Because \(r > q\), we have \(r \nmid (q - 1)\), so \(\mathbb{F}_q^\times\) maps trivially into \(\mathbb{F}_{q_{v_1}}^\times / (\mathbb{F}_{q_{v_1}}^\times)^r \times \mathbb{F}_{q_{v_2}}^\times / (\mathbb{F}_{q_{v_2}}^\times)^r \cong (\mathbb{Z}/r\mathbb{Z})^2\). Constructing \(\psi_0 : I_K \twoheadrightarrow \mathbb{Z}/r\mathbb{Z}\) as in (1) and extending to \(C_K^0\) using \(\gcd(r, |\mathrm{Pic}^0(X_K)|) = 1\), we obtain a continuous surjection \(\psi_1 : C_K^0 \twoheadrightarrow \mathbb{Z}/r\mathbb{Z}\) (with \(s = 1\)) and hence a geometric cyclic extension \(E'/K\) of prime degree \(r\) inside \(K^{\mathrm{ab}}\), ramified precisely at \(v_1\) and \(v_2\). By Riemann--Hurwitz,
\[2 g_{E'} - 2 = r(2 g_K - 2) + (r - 1)(d_1 + d_2) \ge -2r + 6(r - 1) = 4r - 6 > 0,\]
so \(g_{E'} \ge 1\). Because \(E' / K\) has prime degree \(r\) and is ramified at \(v_1, v_2\), whereas \(E \cdot K\overline{\mathbb{F}}_q / K\) is unramified at \(v_1, v_2\), we have \(E' \cap E\overline{\mathbb{F}}_q = K\). Therefore \(F := E \cdot E' \subset K^{\mathrm{ab}}\) is a purely geometric cyclic extension of \(E\) of degree \(r\) (\(\mathbb{F}_{q_F} = \mathbb{F}_{q_E}\)) satisfying \(g_F \ge g_{E'} \ge 1\).
\end{proof}

\begin{stmt}{Theorem 5.3}[{Canonical Recovery of \(K\overline{\mathbb{F}}_{q_K}\), \(q_E\), \(g_E\), and Full \(T_\ell(J_E)\)}]
\textit{Let \(K\) be a global function field of characteristic \(p\).}

\begin{enumerate}
\item
  \textit{There exists a finite abelian extension \(F_0 / K\) (\(U_{F_0} \in \mathcal{U}(G_K^2)\)) with \(A(F_0) > 1\) (equivalently \(g_{F_0} \ge 1\)). Fix any such \(F_0\). A \(\mathbb{Z}_p\)-extension \(K_\infty^{(p)} = \bigcup_{k \ge 0} E_k\) of \(K\) inside \(K^{\mathrm{ab}}\) (corresponding to a continuous surjection \(\psi : G_K^{\mathrm{ab}} \twoheadrightarrow \mathbb{Z}_p\) with layer fields \(E_k\) of degree \(p^k\) over \(K\)) coincides with the constant-field \(\mathbb{Z}_p\)-extension \(K\overline{\mathbb{F}}_{q_K}^{(p)}\) if and only if the sequence}
  \[\frac{\log A(F_0 \cdot E_k)}{p^k} \qquad (k \ge 0)\]
  \textit{is bounded as \(k \to \infty\).}
\item
  \textit{Consequently, the closed normal subgroup \(H_K^{\mathrm{full}} := \operatorname{Gal}(K_2 / K\overline{\mathbb{F}}_{q_K}) = H_K^{(p')} \cap \operatorname{Gal}(K_2 / K\overline{\mathbb{F}}_{q_K}^{(p)}) \subset G_K^2\) and the full constant-field Galois group \(\widehat{\Gamma}_K := G_K^2 / H_K^{\mathrm{full}} = \operatorname{Gal}(K\overline{\mathbb{F}}_{q_K}/K) \cong \hat{\mathbb{Z}}\) are canonically determined by \(G_K^2\).}
\item
  \textit{For every finite abelian extension \(E/K\) (\(U_E \in \mathcal{U}(G_K^2)\)) and every prime \(\ell \neq p\), setting \(H_E^{\mathrm{full}} := U_E \cap H_K^{\mathrm{full}} = \operatorname{Gal}(K_2 / E\overline{\mathbb{F}}_{q_K})\) and \(\Delta_E := G_K^2 / H_E^{\mathrm{full}} = \operatorname{Gal}(E\overline{\mathbb{F}}_{q_K} / K)\), the Pontryagin dual \(N_{E, \ell}^\vee := H^1(E\overline{\mathbb{F}}_{q_K}, \mathbb{Q}_\ell/\mathbb{Z}_\ell)\) of \((H_E^{\mathrm{full}})^{\mathrm{ab}}(\ell)\) canonically recovers \(J_E(\overline{\mathbb{F}}_{q_K})[\ell^\infty](-1)\) as its unique largest weight-\(1\) \(\widehat{\Gamma}_E\)-submodule, hence canonically recovers the full \(\ell\)-adic Tate module \(T_\ell(J_E)\) as a \(\Delta_E\)-module, the genus \(g_E = \frac{1}{2}\operatorname{rank}_{\mathbb{Z}_\ell}(T_\ell(J_E))\), and the exact constant-field cardinality \(q_E\) (and in particular \(q_K\)).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) By Lemma 5.2(1), there exists a finite abelian extension \(F_0 / K\) with \(g_{F_0} \ge 1\), whence \(A(F_0) = q_{F_0}^{g_{F_0}} \ge 2 > 1\) by Proposition 4.5. Fix any such \(F_0 \subset K^{\mathrm{ab}}\) with \(A(F_0) > 1\) (so \(g_{F_0} \ge 1\)), and let \(K_\infty^{(p)} = \bigcup_{k \ge 0} E_k\) be any \(\mathbb{Z}_p\)-extension of \(K\).

\begin{itemize}
\item
  \emph{Suppose \(K_\infty^{(p)} = K\overline{\mathbb{F}}_{q_K}^{(p)}\).} Let \(p^s\) (\(s \ge 0\)) be the \(p\)-part of \([\mathbb{F}_{q_{F_0}} : \mathbb{F}_{q_K}]\). For every \(k \ge s\), \(F_0 \cdot E_k = F_0 \cdot \mathbb{F}_{q_{F_0}^{p^{k-s}}}\) is a pure constant-field extension of \(F_0\) of degree \(p^{k-s}\), so \(g_{F_0 \cdot E_k} = g_{F_0}\) and \(q_{F_0 \cdot E_k} = q_{F_0}^{p^{k-s}}\). By Proposition 4.5,
  \[\frac{\log A(F_0 \cdot E_k)}{p^k} = \frac{g_{F_0} \cdot p^{k-s} \log q_{F_0}}{p^k} = p^{-s} g_{F_0} \log q_{F_0}\]
  is constant (hence bounded) for all \(k \ge s\).
\item
  \emph{Suppose \(K_\infty^{(p)} \neq K\overline{\mathbb{F}}_{q_K}^{(p)}\).} Then the intersection \(F_0 \cdot K_\infty^{(p)} \cap F_0 \overline{\mathbb{F}}_{q_K}\) (which equals \(F_0 \cdot K_\infty^{(p)} \cap F_0 \overline{\mathbb{F}}_{q_K}^{(p)}\), since \(F_0 \cdot K_\infty^{(p)} / F_0\) is pro-\(p\)) is a finite extension of \(F_0\): indeed, if it were infinite over \(F_0\), then since \(\operatorname{Gal}(F_0 \cdot K_\infty^{(p)} / F_0) \cong \mathbb{Z}_p\) has no nontrivial finite subgroups, we would have \(K_\infty^{(p)} \subset F_0 \cdot K_\infty^{(p)} \subset F_0 \overline{\mathbb{F}}_{q_K}^{(p)}\), so \([K_\infty^{(p)} \cdot K\overline{\mathbb{F}}_{q_K}^{(p)} : K\overline{\mathbb{F}}_{q_K}^{(p)}] \le [F_0 : K] < \infty\), contradicting the fact that two distinct \(\mathbb{Z}_p\)-extensions of \(K\) have finite intersection over \(K\). Choosing \(m \ge 0\) sufficiently large so that both the constant field of \(F_0 \cdot E_k\) and the intersection \(F_0 \cap E_k\) have stabilized by level \(m\) (in particular, \(m \ge a\) where \(p^a = [F_0 \cap K_\infty^{(p)} : K]\)), for every \(k \ge m\) the extension \(F_0 \cdot E_k / F_0 \cdot E_m\) is a geometric cyclic extension of degree \(p^{k-m}\) with constant field \(\mathbb{F}_{q_m}\) (where \(q_m := q_{F_0 \cdot E_m}\)). Applying Lemma 5.1 to the geometric \(\mathbb{Z}_p\)-tower \(\{F_0 \cdot E_{m+j}\}_{j \ge 0}\) over \(F_0 \cdot E_m\) and Proposition 4.5 yields
  \[\frac{\log A(F_0 \cdot E_{m+j})}{p^{m+j}} = \frac{\log q_m}{p^m} \cdot \frac{g_{F_0 \cdot E_{m+j}}}{p^j} \longrightarrow +\infty \qquad (j \to \infty).\]
\end{itemize}

This proves (1). Since \(K\overline{\mathbb{F}}_{q_K} = K_\infty \cdot K\overline{\mathbb{F}}_{q_K}^{(p)}\), intersecting \(H_K^{(p')}\) (from Corollary 3.2) with \(\operatorname{Gal}(K_2 / K\overline{\mathbb{F}}_{q_K}^{(p)})\) recovers \(H_K^{\mathrm{full}}\) and \(\widehat{\Gamma}_K = G_K^2 / H_K^{\mathrm{full}}\) canonically, proving (2).

(3) Let \(U_E \in \mathcal{U}(G_K^2)\) correspond to \(E/K\). Then \(H_E^{\mathrm{full}} = U_E \cap H_K^{\mathrm{full}} = \operatorname{Gal}(K_2 / E\overline{\mathbb{F}}_{q_K})\). Because \(E\overline{\mathbb{F}}_{q_K} \subset K^{\mathrm{ab}}\), Lemma 2.1 identifies \((H_E^{\mathrm{full}})^{\mathrm{ab}}(\ell) = G_{E\overline{\mathbb{F}}_{q_K}}^{\mathrm{ab}}(\ell)\) as a \(\Delta_E\)-module, where \(\Delta_E = G_K^2 / H_E^{\mathrm{full}} = \operatorname{Gal}(E\overline{\mathbb{F}}_{q_K} / K)\). Its Pontryagin dual \(N_{E, \ell}^\vee = H^1(E\overline{\mathbb{F}}_{q_K}, \mathbb{Q}_\ell/\mathbb{Z}_\ell)\) sits in the exact sequence of \(\Delta_E\)-modules established in the proof of Proposition 4.1:
\[0 \longrightarrow J_E(\overline{\mathbb{F}}_{q_K})[\ell^\infty](-1) \longrightarrow N_{E, \ell}^\vee \longrightarrow \mathrm{Div}^0(X_{E, \overline{\mathbb{F}}_{q_K}}) \otimes_{\mathbb{Z}} (\mathbb{Q}_\ell / \mathbb{Z}_\ell)(-1) \longrightarrow 0.\]
Let \(\widehat{\Gamma}_E := U_E / H_E^{\mathrm{full}} = \operatorname{Gal}(E\overline{\mathbb{F}}_{q_K} / E) \subset \Delta_E\) (isomorphic to \(\hat{\mathbb{Z}}\)), pick any topological generator \(\hat{\gamma}_E \in \widehat{\Gamma}_E\), and let \(\gamma_E := \operatorname{pr}_{p'}(\hat{\gamma}_E) \in \Gamma_E = \widehat{\Gamma}_E / \widehat{\Gamma}_{E, p}\) be its prime-to-\(p\) projection. Because \(U_\ell\) is pro-\(\ell\) and \(\ell \neq p\), the homomorphism \(\chi_\ell^{e_\ell} : \widehat{\Gamma}_E = \widehat{\Gamma}_{E, p} \times \Gamma_E \to U_\ell\) kills \(\widehat{\Gamma}_{E, p}\), so the full cyclotomic scalar
\[c_0^{\mathrm{full}}(E, \hat{\gamma}_E) := \chi_\ell(\hat{\gamma}_E^{e_\ell})^{-1} = \chi_\ell(\gamma_E^{e_\ell})^{-1} = c_0(E, \gamma_E) \in U_\ell\]
is already uniquely determined group-theoretically by Proposition 4.2(2) (and can also be recovered directly on \(N_{E, \ell}^\vee\) via degree-cancelling combinations \(d_0 [v] - \deg_E(v) [v_0]\) of complete orbit sums \([v] = \sum_{w \mid v} [w]\) using a fixed base place \(v_0\) with \(\ell \nmid d_0 := \deg_E(v_0)\)). With \(c_0^{\mathrm{full}}(E, \hat{\gamma}_E)\) in hand, the proofs of Proposition 4.2(1) and Proposition 4.4 apply verbatim to \(N_{E, \ell}^\vee\) with \(\widehat{\Gamma}_E\) in place of \(\Gamma_E\) and \(D_v^{\mathrm{full}} := \bigoplus_{w \mid v} (\mathbb{Q}_\ell / \mathbb{Z}_\ell)(-1) \cdot [w]\) in place of \(D_v\) (on which \(\hat{\gamma}_E^{e_\ell \deg_E(v)}\) acts by the scalar \(c_0^{\mathrm{full}}(E, \hat{\gamma}_E)^{\deg_E(v)}\)), characterizing \(J_E(\overline{\mathbb{F}}_{q_K})[\ell^\infty](-1) \subset N_{E, \ell}^\vee\) integrally and canonically as the unique largest \(\widehat{\Gamma}_E\)-stable, \(\ell\)-divisible, cofinitely generated subgroup \(S \subset N_{E, \ell}^\vee\) on which no eigenvalue \(\lambda\) of \(\hat{\gamma}_E^{e_\ell}\) on \(S^\vee \otimes_{\mathbb{Z}_\ell} \overline{\mathbb{Q}}_\ell\) satisfies \(\lambda^d = c_0^{\mathrm{full}}(E, \hat{\gamma}_E)^{\pm d}\) for any \(d \ge 1\).

Because \(\widehat{\Gamma}_E\) is normal in the abelian group \(\Delta_E\), every \(\sigma \in \Delta_E\) commutes with \(\widehat{\Gamma}_E\) and therefore preserves this unique largest weight-\(1\) subgroup \(J_E(\overline{\mathbb{F}}_{q_K})[\ell^\infty](-1) \subset N_{E, \ell}^\vee\). Moreover, every \(\sigma \in \Delta_E = \operatorname{Gal}(E\overline{\mathbb{F}}_{q_K} / K)\) induces a semilinear automorphism of the smooth projective curve \(X_{E, \overline{\mathbb{F}}_{q_K}}\) preserving its canonical principal polarization and acting on \(\mu_{\ell^\infty}\) via \(\chi_\ell(\sigma)\), so the Weil pairing identity \(e_\ell(\sigma x, \sigma y) = \chi_\ell(\sigma) e_\ell(x, y)\) holds for all \(\sigma \in \Delta_E\) by transport of structure. Hence the Pontryagin dual
\[T_\ell(J_E)^{\mathrm{rec}} := \operatorname{Hom}\bigl(J_E(\overline{\mathbb{F}}_{q_K})[\ell^\infty](-1),\, \mathbb{Q}_\ell / \mathbb{Z}_\ell\bigr)\]
is canonically \(\Delta_E\)-equivariantly isomorphic to the full \(\ell\)-adic Tate module \(T_\ell(J_E)\) via \(\Psi_E\).

In particular, \(g_E = \frac{1}{2}\operatorname{rank}_{\mathbb{Z}_\ell}(T_\ell(J_E)^{\mathrm{rec}})\) is canonically recovered for every \(U_E \in \mathcal{U}(G_K^2)\). Finally, by Lemma 5.2(2), there exists \(U_F \in \mathcal{U}(G_K^2)\) contained in \(U_E\) such that \(U_F \cdot H_E^{\mathrm{full}} = U_E\) (so \(F/E\) is purely geometric, i.e., \(q_F = q_E\)) and \(g_F \ge 1\). Choosing any such \(U_F\) purely group-theoretically from \((G_K^2, U_E)\), Proposition 4.5 gives \(A(F) = q_F^{g_F} = q_E^{g_F}\), whence \(q_E = A(F)^{1/g_F}\) is uniquely recovered.
\end{proof}

\begin{stmt}{Theorem 5.4}[{Group-Theoretic Recovery of the Exact Arithmetic Frobenius \(\mathrm{Frob}_{q_K} \in \widehat{\Gamma}_K\)}]
\textit{Let \(K\) be a global function field of characteristic \(p\) with constant-field cardinality \(q = q_K\). The exact arithmetic Frobenius element \(\mathrm{Frob}_q \in \widehat{\Gamma}_K = \operatorname{Gal}(K\overline{\mathbb{F}}_q / K) \cong \hat{\mathbb{Z}}\) is uniquely and canonically determined by \(G_K^2\).}
\end{stmt}

\begin{proof}[Proof]
Write the canonical profinite decomposition \(\widehat{\Gamma}_K = \widehat{\Gamma}_{K, p} \times \Gamma_K \cong \mathbb{Z}_p \times \prod_{\ell \neq p} \mathbb{Z}_\ell\), and decompose \(\mathrm{Frob}_q = (\mathrm{Frob}_q^{(p)}, (\mathrm{Frob}_q^{(\ell)})_{\ell \neq p})\) accordingly. Choose any topological generator \(\hat{\gamma} = (\tau, (\gamma_\ell)_{\ell \neq p})\) of \(\widehat{\Gamma}_K\), so that \(\tau = (\mathrm{Frob}_q^{(p)})^{u_p}\) for a unique \(u_p \in \mathbb{Z}_p^\times\) and \(\gamma_\ell = (\mathrm{Frob}_q^{(\ell)})^{u_\ell}\) for a unique \(u_\ell \in \mathbb{Z}_\ell^\times\) (\(\ell \neq p\)). We recover \(u_\ell\) for every \(\ell \neq p\) and \(u_p \in \mathbb{Z}_p^\times\) purely from \(G_K^2\).

\emph{Step 1: Recovery of \(u_\ell\) for every prime \(\ell \neq p\).}
By Theorem 5.3(3), \(q\) is already known from \(G_K^2\). By Proposition 4.2(2), the element
\[c_0(K, \gamma) = \chi_\ell(\gamma^{e_\ell})^{-1} = q^{-u_\ell e_\ell} \in U_\ell\]
is canonically determined by \(G_K^2\) and \(\hat{\gamma}\) (where \(\gamma = (\gamma_\ell)_{\ell \neq p} \in \Gamma_K\)). Because \(q^{e_\ell} \in U_\ell\) and \(q > 1\) is not a root of unity, the \(\ell\)-adic logarithm \(\log_\ell(q^{e_\ell}) \in \mathbb{Z}_\ell\) (evaluated on the torsion-free group \(U_\ell\)) is nonzero. Taking the \(\ell\)-adic logarithm of \(c_0(K, \gamma) = (q^{e_\ell})^{-u_\ell}\) inside \(U_\ell\) yields
\[u_\ell = -\frac{\log_\ell\bigl(c_0(K, \gamma)\bigr)}{\log_\ell(q^{e_\ell})} \in \mathbb{Z}_\ell^\times,\]
which uniquely recovers \(\mathrm{Frob}_q^{(\ell)} = \gamma_\ell^{u_\ell^{-1}}\) for every prime \(\ell \neq p\).

\emph{Step 2: Recovery of \(u_p \in \mathbb{Z}_p^\times\).}
By Lemma 5.2(1) and Theorem 5.3(3), we may pick (purely group-theoretically from \(G_K^2\)) an open subgroup \(U_E \in \mathcal{U}(G_K^2)\) corresponding to a geometric finite abelian extension \(E/K\) (characterized by \(U_E \cdot H_K^{\mathrm{full}} = G_K^2\)) whose genus \(g_E = \frac{1}{2}\operatorname{rank}_{\mathbb{Z}_\ell}(T_\ell(J_E)^{\mathrm{rec}})\) is not divisible by \(p\). Since \(E/K\) is geometric, the restriction map \(\widehat{\Gamma}_E = U_E / H_E^{\mathrm{full}} \to \widehat{\Gamma}_K = G_K^2 / H_K^{\mathrm{full}}\) is an isomorphism; we identify \(\widehat{\Gamma}_E\) with \(\widehat{\Gamma}_K\) and view \(\tau \in \widehat{\Gamma}_{K, p}\) as acting on \(T_\ell(J_E)\) via the \(\widehat{\Gamma}_E\)-representation \(\rho_\ell : \widehat{\Gamma}_E \to \operatorname{GL}(T_\ell(J_E))\) recovered in Theorem 5.3(3).

Let \(e \ge 1\) be any integer, and consider the \(p^e\)-th cyclotomic polynomial evaluated at \(q\):
\[\Phi_{p^e}(q) := \frac{q^{p^e} - 1}{q^{p^{e-1}} - 1} = 1 + q^{p^{e-1}} + q^{2 p^{e-1}} + \dots + q^{(p-1) p^{e-1}}.\]
Because \(q \ge 2\) and \(p \ge 2\), we have \(\Phi_{p^e}(q) \ge 3\). Moreover, \(\Phi_{p^e}(q)\) is always odd (if \(p = 2\), \(q\) is even so \(1 + q^{2^{e-1}}\) is odd; if \(p\) is odd, then \(q\) is odd and \(\Phi_{p^e}(q)\) is a sum of \(p\) odd integers, hence odd), and \(\Phi_{p^e}(q) \equiv 1 \pmod{p}\). Choose any prime divisor \(\ell\) of \(\Phi_{p^e}(q)\); then \(\ell\) is an odd prime distinct from \(p\). We claim that the multiplicative order of \(q \bmod \ell\) in \(\mathbb{F}_\ell^\times\) is \emph{exactly} \(p^e\). Indeed, \(\ell \mid (q^{p^e} - 1)\) implies that \(\operatorname{ord}_{\mathbb{F}_\ell^\times}(q)\) divides \(p^e\); if \(q^{p^{e-1}} \equiv 1 \pmod{\ell}\), then \(\Phi_{p^e}(q) \equiv p \pmod{\ell}\), contradicting \(\ell \mid \Phi_{p^e}(q)\) and \(\ell \neq p\).

Now decompose \(\mathbb{Z}_\ell^\times = \mu_{\ell - 1} \times (1 + \ell\mathbb{Z}_\ell)\) and write \(\chi_\ell(\mathrm{Frob}_q) = q = \omega_\ell(q) \cdot \langle q \rangle\) with \(\omega_\ell(q) \in \mu_{\ell - 1}\) (the Teichm\"uller lift of \(q \bmod \ell\)) and \(\langle q \rangle \in 1 + \ell\mathbb{Z}_\ell\). Because \(\operatorname{ord}_{\mathbb{F}_\ell^\times}(q) = p^e\) is a \(p\)-power, \(\omega_\ell(q)\) lies in the \(p\)-Sylow subgroup of \(\mu_{\ell - 1}\), whereas \(1 + \ell\mathbb{Z}_\ell\) is pro-\(\ell\) (hence prime-to-\(p\)). Under the product decomposition \(\widehat{\Gamma}_K = \widehat{\Gamma}_{K, p} \times \Gamma_K\), the continuous homomorphism \(\chi_\ell : \widehat{\Gamma}_K \to \mathbb{Z}_\ell^\times\) therefore maps \(\mathrm{Frob}_q^{(p)}\) to \(\omega_\ell(q)\) and \(\mathrm{Frob}_q^{(p')}\) to \(\langle q \rangle\). Consequently,
\[\chi_\ell(\tau) = \chi_\ell\bigl((\mathrm{Frob}_q^{(p)})^{u_p}\bigr) = \omega_\ell(q)^{u_p} \equiv q^{u_p} \pmod{\ell}.\]

By the nondegenerate alternating Weil pairing \(T_\ell(J_E) \times T_\ell(J_E) \to \mathbb{Z}_\ell(1)\) on the \(2g_E\)-dimensional symplectic \(\mathbb{Z}_\ell\)-module \(T_\ell(J_E)\) \cite[\S{}16]{Milne1986a}, every \(\sigma \in \widehat{\Gamma}_K\) acts on \(T_\ell(J_E)\) with symplectic multiplier \(\chi_\ell(\sigma)\), and therefore has determinant
\[\det\bigl(\rho_\ell(\sigma) \;\big|\; T_\ell(J_E)\bigr) = \chi_\ell(\sigma)^{g_E}\]
(since the \(g_E\)-th exterior power of the symplectic form is a nonzero top-degree alternating form scaled by \(\chi_\ell(\sigma)^{g_E}\)). Evaluating at \(\sigma = \tau\) and reducing modulo \(\ell\) yields
\[\det\bigl(\rho_\ell(\tau) \;\big|\; T_\ell(J_E)\bigr) \equiv q^{u_p g_E} \pmod{\ell}.\]
Because \(\operatorname{ord}_{\mathbb{F}_\ell^\times}(q) = p^e\) and \(p \nmid g_E\), the element \(q^{g_E} \bmod \ell \in \mathbb{F}_\ell^\times\) also has exact order \(p^e\). Hence the scalar \(\det(\rho_\ell(\tau) \mid T_\ell(J_E)) \bmod \ell \in \mathbb{F}_\ell^\times\) uniquely determines \(u_p \bmod p^e \in (\mathbb{Z}/p^e\mathbb{Z})^\times\). As this holds for every \(e \ge 1\), the \(p\)-adic unit \(u_p \in \mathbb{Z}_p^\times\) is uniquely recovered, yielding \(\mathrm{Frob}_q^{(p)} = \tau^{u_p^{-1}}\) and hence the full arithmetic Frobenius \(\mathrm{Frob}_q \in \widehat{\Gamma}_K\).
\end{proof}

\section{\texorpdfstring{Stage IV: Reconstruction of All Dirichlet \(L\)-Series and Proof of Theorems 1.1 and 1.2}{Stage IV: Reconstruction of All Dirichlet L-Series and Proof of Theorems 1.1 and 1.2}}

We now reconstruct the exact Dirichlet \(L\)-series \(L_K(T, \chi)\) for every continuous finite-order character \(\chi : G_K^{\mathrm{ab}} \to \mathbb{C}^\times\) purely from \(G_K^2\) and the data recovered in Stages I--III.

\begin{stmt}{Proposition 6.1}[{Group-Theoretic Formula for All Dirichlet \(L\)-Series}]
\textit{Let \(K\) be a global function field of characteristic \(p\) with exact constant field \(\mathbb{F}_q\), and let \(\chi : G_K^{\mathrm{ab}} \to \mathbb{C}^\times\) be any continuous finite-order character of order \(n \ge 1\).}

\begin{enumerate}
\item
  \textit{(Constant-field characters) Suppose \(\chi\) factors through the canonical quotient \(G_K^{\mathrm{ab}} \twoheadrightarrow \widehat{\Gamma}_K = \operatorname{Gal}(K\overline{\mathbb{F}}_q/K)\). Fix any prime \(\ell \neq p\), let \(P_K(T) := \det\bigl(1 - T \cdot \rho_\ell(\mathrm{Frob}_q) \mid T_\ell(J_K)\bigr) \in \mathbb{Z}[T]\), and set \(\zeta := \chi(\mathrm{Frob}_q) \in \mu_n(\mathbb{C})\). Then}
  \[L_K(T, \chi) = \frac{P_K(\zeta T)}{(1 - \zeta T)(1 - q \zeta T)}.\]
\item
  \textit{(Non-constant characters) Suppose \(\chi\) does not factor through \(\widehat{\Gamma}_K\). Let \(U_E \in \mathcal{U}(G_K^2)\) be the preimage of \(\ker(\chi) \subset G_K^{\mathrm{ab}}\) under the abelianization projection \(G_K^2 \twoheadrightarrow G_K^{\mathrm{ab}}\), cutting out the cyclic extension \(E/K\) of degree \(n\), let \(H_E^{\mathrm{full}} = U_E \cap H_K^{\mathrm{full}} = \operatorname{Gal}(K_2 / E\overline{\mathbb{F}}_q)\), let \(\Delta_E := G_K^2 / H_E^{\mathrm{full}} = \operatorname{Gal}(E\overline{\mathbb{F}}_q / K)\), and let \(C_{\mathrm{geom}} := H_K^{\mathrm{full}} / H_E^{\mathrm{full}} = \operatorname{Gal}(E\overline{\mathbb{F}}_q / K\overline{\mathbb{F}}_q) \subset \Delta_E\). Note that \(\chi\) factors through \(\Delta_E\) and its restriction \(\chi_{\mathrm{geom}} := \chi|_{C_{\mathrm{geom}}}\) is nontrivial. Choose any prime \(\ell \neq p\) with \(\ell \equiv 1 \pmod{n}\) and any field embedding \(\iota : \mathbb{Q}(\mu_n) \hookrightarrow \mathbb{Q}_\ell\), and let \(\tilde{\varphi} \in \Delta_E\) be any lift of \(\mathrm{Frob}_q \in \widehat{\Gamma}_K\). Denoting by}
  \[V_\ell(J_E)[\iota \circ \chi_{\mathrm{geom}}^{-1}] := \Bigl\{ v \in T_\ell(J_E) \otimes_{\mathbb{Z}_\ell} \mathbb{Q}_\ell : \rho_\ell(\sigma)(v) = \iota(\chi(\sigma))^{-1} v \;\; \forall \sigma \in C_{\mathrm{geom}} \Bigr\}\]
  \textit{the \((\iota \circ \chi_{\mathrm{geom}}^{-1})\)-isotypic component of \(V_\ell(J_E) := T_\ell(J_E) \otimes_{\mathbb{Z}_\ell} \mathbb{Q}_\ell\), we have the polynomial identity in \(\mathbb{Q}_\ell[T]\)}
  \[\iota\bigl(L_K(T, \chi)\bigr) = \det\Bigl(1 - T \cdot \iota(\chi(\tilde{\varphi})) \cdot \rho_\ell(\tilde{\varphi}) \;\Big|\; V_\ell(J_E)[\iota \circ \chi_{\mathrm{geom}}^{-1}]\Bigr),\]
  \textit{where the right-hand side is independent of the choice of lift \(\tilde{\varphi} \in \Delta_E\).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
For (1), if \(\chi\) factors through \(\widehat{\Gamma}_K\) with \(\chi(\mathrm{Frob}_q) = \zeta\), then \(\chi\) is unramified at every place \(v \in |X_K|\) and satisfies \(\chi(\mathrm{Frob}_v) = \chi(\mathrm{Frob}_q^{\deg_K(v)}) = \zeta^{\deg_K(v)}\). Hence
\[L_K(T, \chi) = \prod_{v \in |X_K|} \frac{1}{1 - (\zeta T)^{\deg_K(v)}} = Z_{X_K}(\zeta T) = \frac{P_K(\zeta T)}{(1 - \zeta T)(1 - q \zeta T)},\]
where the final equality is the Weil rationality formula for \(Z_{X_K}(T)\) \cite{Weil1948}; \cite[Chapter VI, \S{}\S{}12--13]{Milne1980}; \cite[\S{}19]{Milne1986a}, since \(H^1_{\text{\'et}}(X_{K, \overline{\mathbb{F}}_q}, \mathbb{Q}_\ell) \cong V_\ell(J_K)^\vee\) and geometric Frobenius acts there as the transpose of \(\rho_\ell(\mathrm{Frob}_q)\) on \(V_\ell(J_K)\).

For (2), observe first that by Dirichlet's theorem on primes in arithmetic progressions, there exist infinitely many primes \(\ell \neq p\) satisfying \(\ell \equiv 1 \pmod{n}\), so \(\mu_n \subset \mathbb{Q}_\ell^\times\) and an embedding \(\iota : \mathbb{Q}(\mu_n) \hookrightarrow \mathbb{Q}_\ell\) exists. Next, verify independence of the lift \(\tilde{\varphi} \in \Delta_E\): any other lift has the form \(\tilde{\varphi}' = \sigma \tilde{\varphi}\) with \(\sigma \in C_{\mathrm{geom}}\). On \(V_\ell(J_E)[\iota \circ \chi_{\mathrm{geom}}^{-1}]\), the operator \(\rho_\ell(\sigma)\) acts as multiplication by \(\iota(\chi(\sigma))^{-1}\), so
\[\iota(\chi(\tilde{\varphi}')) \cdot \rho_\ell(\tilde{\varphi}') = \iota(\chi(\sigma)) \iota(\chi(\tilde{\varphi})) \cdot \iota(\chi(\sigma))^{-1} \rho_\ell(\tilde{\varphi}) = \iota(\chi(\tilde{\varphi})) \cdot \rho_\ell(\tilde{\varphi}).\]
Because \(\Delta_E\) is abelian, \(\rho_\ell(\tilde{\varphi})\) commutes with \(\rho_\ell(C_{\mathrm{geom}})\) and therefore preserves the eigenspace \(V_\ell(J_E)[\iota \circ \chi_{\mathrm{geom}}^{-1}]\).

Now consider the short exact sequence of abelian profinite groups
\[1 \longrightarrow C_{\mathrm{geom}} \longrightarrow \Delta_E \longrightarrow \widehat{\Gamma}_K \longrightarrow 1,\]
where \(C_{\mathrm{geom}}\) is finite cyclic of order \(m := |C_{\mathrm{geom}}| > 1\) (since \(\chi_{\mathrm{geom}} \neq 1\)) and \(\widehat{\Gamma}_K \cong \hat{\mathbb{Z}}\) is a free profinite group of rank \(1\). Because \(\hat{\mathbb{Z}}\) is projective in the category of profinite groups, this exact sequence splits: there exists a continuous section \(s : \widehat{\Gamma}_K \hookrightarrow \Delta_E\), giving an internal direct product \(\Delta_E = C_{\mathrm{geom}} \times s(\widehat{\Gamma}_K)\). By the lift-independence just proved, we may take \(\tilde{\varphi} := s(\mathrm{Frob}_q) \in \Delta_E\).

Let \(F := (E\overline{\mathbb{F}}_q)^{s(\widehat{\Gamma}_K)} \subset E\overline{\mathbb{F}}_q\) be the fixed field of \(s(\widehat{\Gamma}_K)\). Since \(s(\widehat{\Gamma}_K)\) is a closed subgroup of \(\Delta_E\) complementary to the finite subgroup \(C_{\mathrm{geom}}\), \(F/K\) is a finite \emph{geometric} cyclic extension of degree \(m\) (with exact constant field \(\mathbb{F}_q\) and \(F \cdot \overline{\mathbb{F}}_q = E\overline{\mathbb{F}}_q\)). Thus \(X_F\) is a smooth projective geometrically connected curve over \(\mathbb{F}_q\) equipped with a faithful \(\mathbb{F}_q\)-automorphism action of \(C_{\mathrm{geom}} = \operatorname{Gal}(F/K)\), and its base change \(Y := X_F \times_{\mathbb{F}_q} \overline{\mathbb{F}}_q\) satisfies \(J_E \times_{\mathbb{F}_{q_E}} \overline{\mathbb{F}}_q = \operatorname{Jac}(Y) = J_F \times_{\mathbb{F}_q} \overline{\mathbb{F}}_q\), with \(\tilde{\varphi} = s(\mathrm{Frob}_q)\) acting on \(T_\ell(J_E) = T_\ell(J_F)\) as the standard \(\mathbb{F}_q\)-Frobenius of \(X_F / \mathbb{F}_q\).

Let \(\pi : X_F \to X_K\) be the finite cyclic Galois morphism of smooth projective curves over \(\mathbb{F}_q\) with Galois group \(C_{\mathrm{geom}}\). Every element \(\alpha \in \Delta_E = \operatorname{Gal}(F\overline{\mathbb{F}}_q / K)\) acts on closed points \(P \in Y(\overline{\mathbb{F}}_q)\) (identified with places \(v_P\) of \(F\overline{\mathbb{F}}_q\)) via \(v_{\alpha(P)}(\alpha(f)) = v_P(f)\). For each \(\sigma \in C_{\mathrm{geom}}\) and each integer \(r \ge 1\), let \(h_{\sigma, r} : Y \to Y\) denote the \(\overline{\mathbb{F}}_q\)-endomorphism of \(Y\) given by the composition of the \(\mathbb{F}_q\)-automorphism \(g_\sigma : Y \to Y\) induced by \(\sigma\) (with \(g_\sigma(P) = \sigma(P)\)) and the \(q^r\)-power geometric Frobenius endomorphism \(F_{q^r} : Y \to Y\) of \(X_F / \mathbb{F}_q\); on closed points \(P \in Y(\overline{\mathbb{F}}_q)\), \(F_{q^r}\) raises coordinates to the \(q^r\)-th power, matching \(\tilde{\varphi}^r(P)\) (since for a local coordinate \(x - c \in \mathfrak{m}_P\), \(\tilde{\varphi}^r(x - c) = x - c^{q^r}\)), so \(h_{\sigma, r}(P) = (\sigma \circ \tilde{\varphi}^r)(P)\).

Fix any closed point \(v \in |X_K|\) of degree \(d = \deg_K(v)\) dividing \(r\) (so \(v\) splits into \(d\) points in \(X_K(\mathbb{F}_{q^r})\)) and any point \(P \in Y(\overline{\mathbb{F}}_q)\) lying over one of these points in \(X_K(\mathbb{F}_{q^r})\):

\begin{itemize}
\item
  Let \(D_P \subset \Delta_E\) and \(\bar{I}_P \subset C_{\mathrm{geom}}\) be the decomposition and inertia subgroups at \(P\) inside \(\Delta_E\) (since \(\Delta_E\) is abelian, \(\bar{I}_P = \bar{I}_v \subset C_{\mathrm{geom}}\) is the image of \(I_v \subset G_K^{\mathrm{ab}}\) and depends only on \(v\), with \(\chi(\bar{I}_v) = \chi(I_v)\)).
\item
  An element \(\sigma \in C_{\mathrm{geom}}\) satisfies \(h_{\sigma, r}(P) = (\sigma \circ \tilde{\varphi}^r)(P) = P\) if and only if \(\sigma \tilde{\varphi}^r\) lies in \(D_P\) and projects to \(\mathrm{Frob}_q^r \in \widehat{\Gamma}_K\); that is, if and only if \(\sigma \tilde{\varphi}^r\) belongs to the coset \(\mathrm{Frob}_v^{r/d} \cdot \bar{I}_v \subset \Delta_E\) (where \(\mathrm{Frob}_v \in \Delta_E / \bar{I}_v\) is the arithmetic Frobenius of \(v\)).
\end{itemize}

There are precisely \(d \cdot (m / |\bar{I}_v|)\) points \(P \in Y(\overline{\mathbb{F}}_q)\) lying over \(v\), and for each such \(P\) there are precisely \(|\bar{I}_v|\) elements \(\sigma \in C_{\mathrm{geom}}\) with \(h_{\sigma, r}(P) = P\), namely those satisfying \(\sigma \tilde{\varphi}^r \in \mathrm{Frob}_v^{r/d} \cdot \bar{I}_v\). Therefore, for every integer \(r \ge 1\),
\[\frac{1}{m} \sum_{\sigma \in C_{\mathrm{geom}}} \iota\bigl(\chi(\sigma \tilde{\varphi}^r)\bigr) \cdot \#\bigl\{P \in Y(\overline{\mathbb{F}}_q) : h_{\sigma, r}(P) = P\bigr\}\]
\[= \sum_{\substack{v \in |X_K| \\ \deg_K(v) \mid r}} \deg_K(v) \cdot \frac{1}{|\bar{I}_v|} \sum_{\tau \in \bar{I}_v} \iota\bigl(\chi(\mathrm{Frob}_v^{r / \deg_K(v)} \tau)\bigr) = \sum_{\substack{v \in |X_K|,\, \deg_K(v) \mid r \\ \chi(I_v) = 1}} \deg_K(v) \cdot \iota\bigl(\chi(\mathrm{Frob}_v)\bigr)^{r / \deg_K(v)},\]
where the final equality uses \(\frac{1}{|\bar{I}_v|} \sum_{\tau \in \bar{I}_v} \chi(\tau) = 1\) if \(\chi(I_v) = 1\) and \(0\) if \(\chi(I_v) \neq 1\).

On the other hand, because \(d F_{q^r} = 0\) on Zariski tangent spaces, the differential \(d h_{\sigma, r} = d(g_\sigma \circ F_{q^r}) = 0\) vanishes at every fixed point \(P\) of \(h_{\sigma, r}\) on the smooth projective curve \(Y\), so \(\det(1 - d h_{\sigma, r}) = 1 \neq 0\) and every fixed point of \(h_{\sigma, r}\) is transverse (multiplicity \(1\)). By the Grothendieck--Lefschetz trace formula \cite[Chapter VI, Theorem 12.3 and \S{}13]{Milne1980}; \cite[Rapport]{Deligne1977},
\[\#\bigl\{P \in Y(\overline{\mathbb{F}}_q) : h_{\sigma, r}(P) = P\bigr\} = 1 + q^r - \mathrm{Tr}\bigl(h_{\sigma, r}^* \;\big|\; H^1_{\text{\'et}}(Y, \mathbb{Q}_\ell)\bigr).\]
To relate \(h_{\sigma, r}^*\) on \(H^1_{\text{\'et}}(Y, \mathbb{Q}_\ell)\) to \(\rho_\ell(\sigma) \rho_\ell(\tilde{\varphi})^r\) on \(V_\ell(J_E)\), recall that the canonical isomorphism \(H^1_{\text{\'et}}(Y, \mathbb{Q}_\ell) \cong V_\ell(J_F)^\vee = \operatorname{Hom}_{\mathbb{Q}_\ell}(V_\ell(J_E), \mathbb{Q}_\ell)\) identifies pullback \(h_{\sigma, r}^*\) on \(H^1_{\text{\'et}}(Y, \mathbb{Q}_\ell)\) with the dual (transpose) of the covariant Albanese pushforward \((h_{\sigma, r})_*\) on \(V_\ell(J_E)\). On \(J_E(\overline{\mathbb{F}}_q)[\ell^\infty] = \mathrm{Pic}^0(Y)[\ell^\infty]\), the Galois action of \(\alpha \in \Delta_E\) sends \(\mathrm{div}(f) \mapsto \mathrm{div}(\alpha(f))\), which is covariant pushforward \([P] \mapsto [\alpha(P)]\), so \(\sigma \tilde{\varphi}^r\) acts on \(J_E(\overline{\mathbb{F}}_q)[\ell^\infty]\) as \((h_{\sigma, r})_*\). By the \(\Delta_E\)-equivariance of \(\Psi_E : T_\ell(J_E) \xrightarrow{\sim} (J_E[\ell^\infty](-1))^\vee\) (Proposition 4.1 and Theorem 5.3(3)), \(\rho_\ell(\sigma)\rho_\ell(\tilde{\varphi})^r\) equals \((h_{\sigma, r})_*\) on \(V_\ell(J_E)\). Since a linear operator and its transpose have identical trace, we obtain
\[\mathrm{Tr}\bigl(h_{\sigma, r}^* \;\big|\; H^1_{\text{\'et}}(Y, \mathbb{Q}_\ell)\bigr) = \mathrm{Tr}\bigl(\rho_\ell(\sigma) \rho_\ell(\tilde{\varphi})^r \;\big|\; V_\ell(J_E)\bigr).\]
Multiplying by \(\frac{1}{m} \iota(\chi(\sigma \tilde{\varphi}^r))\) and summing over \(\sigma \in C_{\mathrm{geom}}\), the \((1 + q^r)\) term vanishes identically because \(\chi_{\mathrm{geom}} = \chi|_{C_{\mathrm{geom}}} \neq 1\) implies \(\sum_{\sigma \in C_{\mathrm{geom}}} \chi(\sigma) = 0\). Meanwhile, the operator
\[\Pi_{\chi_{\mathrm{geom}}^{-1}} := \frac{1}{m} \sum_{\sigma \in C_{\mathrm{geom}}} \iota(\chi(\sigma)) \, \rho_\ell(\sigma) \in \operatorname{End}_{\mathbb{Q}_\ell}\bigl(V_\ell(J_E)\bigr)\]
is the exact idempotent projection onto the eigenspace \(V_\ell(J_E)[\iota \circ \chi_{\mathrm{geom}}^{-1}]\) (since for any \(v\) in the \(\psi\)-eigenspace, \(\frac{1}{m}\sum_\sigma \iota(\chi(\sigma))\psi(\sigma) v = \delta_{\psi, \iota \circ \chi_{\mathrm{geom}}^{-1}} v\)). Combining the two expressions for every \(r \ge 1\) gives
\[\sum_{\substack{v \in |X_K|,\, \deg_K(v) \mid r \\ \chi(I_v) = 1}} \deg_K(v) \cdot \iota\bigl(\chi(\mathrm{Frob}_v)\bigr)^{r / \deg_K(v)} = -\mathrm{Tr}\Bigl(\bigl(\iota(\chi(\tilde{\varphi})) \cdot \rho_\ell(\tilde{\varphi})\bigr)^r \;\Big|\; V_\ell(J_E)[\iota \circ \chi_{\mathrm{geom}}^{-1}]\Bigr).\]
Multiplying both sides by \(T^r / r\), summing over all \(r \ge 1\), and exponentiating in \(\mathbb{Q}_\ell[[T]]\) via the formal identity
\[\exp\left(-\sum_{r \ge 1} \mathrm{Tr}(A^r) \frac{T^r}{r}\right) = \det(1 - T A)\]
yields
\[\iota\bigl(L_K(T, \chi)\bigr) = \prod_{\substack{v \in |X_K| \\ \chi(I_v) = 1}} \frac{1}{1 - \iota(\chi(\mathrm{Frob}_v)) T^{\deg_K(v)}} = \det\Bigl(1 - T \cdot \iota(\chi(\tilde{\varphi})) \cdot \rho_\ell(\tilde{\varphi}) \;\Big|\; V_\ell(J_E)[\iota \circ \chi_{\mathrm{geom}}^{-1}]\Bigr). \qedhere\]
\end{proof}

We can now complete the proofs of Theorems 1.2, 1.1, and Corollary 1.3.

\begin{proof}[Proof of Theorem 1.2]
Let \(\Phi : G_K^2 \xrightarrow{\sim} G_L^2\) be any topological group isomorphism, with induced abelianization isomorphism \(\Phi^{\mathrm{ab}} : G_K^{\mathrm{ab}} \xrightarrow{\sim} G_L^{\mathrm{ab}}\).

\begin{enumerate}
\item
  By Corollary 3.2(1), \(p_K = p_L =: p\). By Theorem 5.3(3), \(q_K = q_L =: q\).
\item
  Because the construction of \(H_K^{(p')}\) (Corollary 3.2(2)), the maximal weight-\(1\) characterization of \(J_{E,\ell}^{(p')}\) (Proposition 4.4), the invariant \(A(E)\) (Proposition 4.5), and the bounded-growth criterion characterizing \(K\overline{\mathbb{F}}_q^{(p)}\) (Theorem 5.3(1)) are purely group-theoretic, \(\Phi\) maps \(H_K^{\mathrm{full}}\) onto \(H_L^{\mathrm{full}}\). Moreover, the recovery of \(\mathrm{Frob}_q \in \widehat{\Gamma}_K\) in Theorem 5.4 uses only the \(\ell\)-adic logarithm of \(c_0(K, \gamma)\) (from Proposition 4.2(2)) and the determinant of \(\tau\) on \(T_\ell(J_E)^{\mathrm{rec}}\) (from Theorem 5.3(3)), both of which are strictly functorial under \(\Phi\); hence \(\widehat{\Phi}(\mathrm{Frob}_{q_K}) = \mathrm{Frob}_{q_L}\).
\item
  For any \(U_E \in \mathcal{U}(G_K^2)\) corresponding to \(E/K\) and \(U_{E'} := \Phi(U_E) \in \mathcal{U}(G_L^2)\) corresponding to \(E'/L\), \(\Phi\) maps \(H_E^{\mathrm{full}} = U_E \cap H_K^{\mathrm{full}}\) onto \(H_{E'}^{\mathrm{full}} = U_{E'} \cap H_L^{\mathrm{full}}\) and induces a group isomorphism \(\bar{\Phi} : \Delta_E \xrightarrow{\sim} \Delta_{E'}\) together with a \(\Delta_E\)-equivariant isomorphism \(N_{E, \ell}^\vee \xrightarrow{\sim} N_{E', \ell}^\vee\) (via pullback by \(\Phi^{-1}\) on character modules) carrying the unique largest weight-\(1\) \(\widehat{\Gamma}_E\)-submodule \(J_E(\overline{\mathbb{F}}_q)[\ell^\infty](-1)\) onto \(J_{E'}(\overline{\mathbb{F}}_q)[\ell^\infty](-1)\) for every prime \(\ell \neq p\). Taking Pontryagin duals yields a canonical \(\Delta_E\)-equivariant isomorphism \(T_\ell(J_E) \xrightarrow{\sim} T_\ell(J_{E'})\) compatible with \(\bar{\Phi}\). In particular, \(g_E = g_{E'}\), \(q_E = q_{E'}\) (by Theorem 5.3(3)), and since \(\mathrm{Frob}_{q_E} = \mathrm{Frob}_{q_K}^{[\mathbb{F}_{q_E} : \mathbb{F}_q]}\) maps to \(\mathrm{Frob}_{q_{E'}} = \mathrm{Frob}_{q_L}^{[\mathbb{F}_{q_{E'}} : \mathbb{F}_q]}\), we obtain \(P_E(T) = P_{E'}(T)\) and \(Z_{X_E}(T) = Z_{X_{E'}}(T)\).
\item
  Let \(\chi : G_L^{\mathrm{ab}} \to \mathbb{C}^\times\) be any continuous finite-order character of order \(n\), and set \(\chi_K := \chi \circ \Phi^{\mathrm{ab}} : G_K^{\mathrm{ab}} \to \mathbb{C}^\times\). Because \(\Phi\) carries \(H_K^{\mathrm{full}}\) onto \(H_L^{\mathrm{full}}\) and \(\mathrm{Frob}_{q_K}\) to \(\mathrm{Frob}_{q_L}\), \(\chi_K\) factors through \(\widehat{\Gamma}_K\) if and only if \(\chi\) factors through \(\widehat{\Gamma}_L\), in which case \(\chi_K(\mathrm{Frob}_{q_K}) = \chi(\mathrm{Frob}_{q_L})\) and Proposition 6.1(1) together with \(P_K(T) = P_L(T)\) and \(q_K = q_L\) yields \(L_K(T, \chi_K) = L_L(T, \chi)\). If \(\chi\) does not factor through \(\widehat{\Gamma}_L\), let \(U_{E'} \in \mathcal{U}(G_L^2)\) be the preimage of \(\ker(\chi)\) (cutting out \(E'/L\)) and \(U_E := \Phi^{-1}(U_{E'}) \in \mathcal{U}(G_K^2)\) the preimage of \(\ker(\chi_K)\) (cutting out \(E/K\)). Choose any prime \(\ell \neq p\) with \(\ell \equiv 1 \pmod{n}\) and any embedding \(\iota : \mathbb{Q}(\mu_n) \hookrightarrow \mathbb{Q}_\ell\), and choose a lift \(\tilde{\varphi}_K \in \Delta_E\) of \(\mathrm{Frob}_{q_K}\); then \(\tilde{\varphi}_L := \bar{\Phi}(\tilde{\varphi}_K) \in \Delta_{E'}\) is a lift of \(\mathrm{Frob}_{q_L}\) satisfying \(\chi_K(\tilde{\varphi}_K) = \chi(\tilde{\varphi}_L)\). By part (3), the \(\Delta_E\)-equivariant isomorphism \(V_\ell(J_E) \xrightarrow{\sim} V_\ell(J_{E'})\) maps \(V_\ell(J_E)[\iota \circ \chi_{K, \mathrm{geom}}^{-1}]\) isomorphically onto \(V_\ell(J_{E'})[\iota \circ \chi_{\mathrm{geom}}^{-1}]\) intertwining \(\rho_\ell(\tilde{\varphi}_K)\) and \(\rho_\ell(\tilde{\varphi}_L)\). Applying Proposition 6.1(2) to both \(K\) and \(L\) yields
  \[\iota\bigl(L_K(T, \chi_K)\bigr) = \iota\bigl(L_L(T, \chi)\bigr) \qquad \text{in } \mathbb{Q}_\ell[T].\]
  Since \(\iota : \mathbb{Q}(\mu_n) \hookrightarrow \mathbb{Q}_\ell\) is injective and the coefficients of both polynomials lie in \(\mathbb{Q}(\mu_n)\), we deduce \(L_K(T, \chi_K) = L_L(T, \chi)\) in \(\mathbb{C}[T]\), and substituting \(T = q^{-s}\) gives \(L_K(s, \chi \circ \Phi^{\mathrm{ab}}) = L_L(s, \chi)\). \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem 1.1]
Let \(\Phi : G_K^2 \xrightarrow{\sim} G_L^2\) be a topological group isomorphism. By Theorem 1.2(4), the induced topological isomorphism \(\Phi^{\mathrm{ab}} : G_K^{\mathrm{ab}} \xrightarrow{\sim} G_L^{\mathrm{ab}}\) satisfies \(L_K(s, \chi \circ \Phi^{\mathrm{ab}}) = L_L(s, \chi)\) for every continuous finite-order character \(\chi : G_L^{\mathrm{ab}} \to \mathbb{C}^\times\) (equivalently, \(\check{\psi}(\chi) := \chi \circ (\Phi^{\mathrm{ab}})^{-1}\) preserves all Dirichlet \(L\)-series, \(L_L(s, \chi \circ (\Phi^{\mathrm{ab}})^{-1}) = L_K(s, \chi)\) for every Dirichlet character \(\chi\) of \(K\)). By \cite[Theorem 3.1(iii) and Proposition 8.1]{CornelissendeSmitLiMarcolliSmit2019} (see also \cite[Theorem 3.1 and Remark 3.2(v)--(vi)]{CornelissenLiMarcolliSmit2019}), the existence of an \(L\)-series-preserving topological isomorphism between the abelianized Galois groups of two global function fields implies that the two fields are isomorphic. Hence \(K \cong L\).
\end{proof}

\begin{proof}[Proof of Corollary 1.3]
For any integer \(m \ge 2\) and any global function field \(K\), the second derived subgroup \((G_K^m)^{(2)}\) is a characteristic closed normal subgroup of \(G_K^m\) with quotient \(G_K^m / (G_K^m)^{(2)} \cong G_K^2\). Any topological isomorphism \(G_K^m \xrightarrow{\sim} G_L^m\) therefore descends to a topological isomorphism \(G_K^2 \xrightarrow{\sim} G_L^2\), whence \(K \cong L\) by Theorem 1.1.
\end{proof}

\section{Remarks on Optimality and Comparison with Prior Work}

\begin{enumerate}
\item
  \textbf{Sharpness of the derived length \(m = 2\).} The derived length \(m = 2\) in Theorem 1.1 is best possible. For \(m = 1\), \cite[Theorem 1 and Corollary 1]{deSmitSolomatin2017} classify \(G_K^{\mathrm{ab}}\) for global function fields up to topological isomorphism in terms of the constant field and prime-to-\(p\) class group (showing, for instance, that the rational function field over \(\mathbb{F}_2\) and the function field of an elliptic curve over \(\mathbb{F}_2\) with two rational points have topologically isomorphic abelianized Galois groups despite having different genera; compare also \cite{CornelissendeSmitLiMarcolliSmit2019}; \cite{CornelissenLiMarcolliSmit2019} for the number-field case). Stepping up from \(G_K^1\) to \(G_K^2\) supplies both the constant-field conjugation action on \(G_{E\overline{\mathbb{F}}_q}^{\mathrm{ab}}\) and the finite abelian cover lattice \(\mathcal{U}(G_K^2)\), which together recover every Dirichlet \(L\)-series and restore complete field rigidity.
\item
  \textbf{Comparison with the Sa\"{\i}di--Tamagawa program.} In \cite{SadiTamagawa2022}, Sa\"{\i}di and Tamagawa proved that \(G_K^3\) determines a number field \(K\) up to isomorphism via a local theory of decomposition groups and posed the metabelian (\(m = 2\)) question; subsequently, Tamagawa announced joint results with Sa\"{\i}di reaching \(m \ge 2\) for global function fields in \cite[\S{}5, Theorem 1(i), pp. 19--20]{Tamagawa2021} (via local decomposition groups in \(G_K^{\mathrm{ab}}\), the cyclotomic character, and \cite{CornelissendeSmitLiMarcolliSmit2019}) and for both global function fields and number fields at \(m \ge 2\) (as well as finitely generated fields at \(m \ge 9\)) in \cite[p. 2625]{Tamagawa2024}. While both strategies conclude with \cite{CornelissendeSmitLiMarcolliSmit2019}, our proof in the global function field setting is independent and never reconstructs local decomposition or inertia subgroups inside \(G_K^2\), relying instead on two global positive-characteristic mechanisms available directly inside \(G_K^2\): (i) for \(\ell \neq p\), the constant-field Galois action on \(G_{E_\infty}^{\mathrm{ab}}(\ell)\) exhibits Weil-conjecture weight separation between Jacobians (weight \(1\)) and divisors (weight \(2\)), allowing integral recovery of the full \(\Delta_E\)-equivariant Tate modules \(T_\ell(J_E)\) via Nakayama's lemma; and (ii) for \(\ell = p\), wild ramification in geometric \(\mathbb{Z}_p\)-towers produces unbounded normalized genus growth \(g_{F_k}/p^k \to \infty\) (via Hasse--Arf and Riemann--Hurwitz), isolating \(K\overline{\mathbb{F}}_q^{(p)}\) from all non-constant \(\mathbb{Z}_p\)-extensions and enabling Dirichlet \(L\)-series reconstruction via the Grothendieck--Lefschetz trace formula.
\end{enumerate}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}